\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{geometry,graphicx,booktabs,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{152C3B}
\definecolor{accent}{HTML}{00635F}
\definecolor{subtle}{HTML}{4A5F6A}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Sign bias of random permutation patterns},
 pdfauthor={Matthew Maggio},pdfsubject={Permutation patterns and asymptotic enumeration},
 pdfkeywords={permutation patterns, parity, inversions, asymptotic enumeration, randomness extraction, packing, planted orders}}
\fancypagestyle{first}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\inv}{\operatorname{inv}}

\newcommand{\corr}{\operatorname{corr}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\cross}[1]{\widehat P_{#1}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{first}
\begin{center}
{\sffamily\bfseries\color{ink}\fontsize{23}{27}\selectfont
Sign bias of random permutation patterns\par}
\vspace{12pt}
{\large Matthew Maggio}\par
\vspace{2pt}
Runlev \quad\textcolor{subtle}{\textbar}\quad
\href{https://orcid.org/0009-0005-0234-5656}{ORCID 0009-0005-0234-5656}
\end{center}
\vspace{3pt}
\begin{abstract}
\noindent
Choose \(r\) positions of a permutation of \(M\) letters uniformly without
replacement. How often can the induced pattern favor one sign? Let
\(N_{M,r}(H)\) be the number of permutations whose mean sign over all
choices is at least \(e^{-H}\) in absolute value. We prove that
\[
 \log N_{M,r}(H)=M\ph\!\left(\frac{HM}{2r^2}\right)+o(M),\qquad
 \ph(y)=(1+y)\log(1+y)-y\log y,
\]
when \(r\to\infty\), \(r\log r=o(M)\), \(H\log r=o(r)\) and \(H\) is
bounded below by a positive constant. To the same accuracy this is the log
number of permutations with at most \(HM^2/(2r^2)\) inversions. At the
natural scale \(r=\lfloor\beta\sqrt M\rfloor\), \(H=\alpha\log M\) it
equals \(M\log\log M+(1+\log(\alpha/(2\beta^2)))M+o(M)\). The formula
fails if \(r\log r=o(M)\), \(H=o(r)\) and \(H\log r/r\) tends to a
limit in \((1,\infty]\). The upper
bound combines two finite inequalities for a single permutation. One
involves the jumps between consecutive ranks and the other the cancellation
inside isolated pairs of sampled points. The lower bound uses permutations
that preserve short consecutive blocks. We apply the count to three
problems. They ask how much min-entropy makes the sign on a public random
subset nearly fair, how many orders can have pairwise almost uncorrelated
signs, and how many noisy subset signs reveal that an unknown order is
present.

\medskip\noindent
\textbf{2020 Mathematics Subject Classification.} Primary 05A16.
Secondary 05A05, 60C05, 94B65.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The mean sign and its natural scale}
Two orderings of the same labels can disagree on many comparisons and
still agree, on most short lists, about the parity of the number of swaps
needed to sort the list. We count the orderings for which this happens.

Label the letters by their ranks in the first order. Their ranks in the
second order give a permutation \(g\in S_M\), where
\([M]=\{1,\ldots,M\}\). For \(T\subseteq[M]\) set
\[
 \inv_g(T)=\#\{(i,j)\in T^2:i<j,\ g(i)>g(j)\},\qquad
 \epsilon_g(T)=(-1)^{\inv_g(T)},
\]
and write \(\inv(g)=\inv_g([M])\). The statistic of interest is the mean sign
\begin{equation}\label{eq:F}
 F_r(g)=\binom Mr^{-1}\sum_{|T|=r}\epsilon_g(T),\qquad 1\le r\le M.
\end{equation}
The product of the two signs that sort \(T\) in the two orders is
\(\epsilon_g(T)\), so the parities agree on a uniform \(r\)-subset with
probability \((1+F_r(g))/2\). We count biases of both signs,
\begin{equation}\label{eq:N}
 N_{M,r}(H)=\#\{g\in S_M:|F_r(g)|\ge e^{-H}\}.
\end{equation}
All logarithms are natural unless a base is indicated.

\paragraph{Why \(r\asymp\sqrt M\) is the natural scale.}
Suppose that every inversion of \(g\) joins two positions at distance at
most \(k\). A uniform \(r\)-subset contains on average at most \(r^2k/M\)
pairs of positions this close. Thus if \(r^2k/M\to0\), the sample misses
every inversion and has sign \(+1\) with probability \(1-o(1)\).
For an example on the square-root scale, let \(g\) exchange \(2i-1\) and
\(2i\) for \(1\le i\le\lfloor M/2\rfloor\), fixing any unpaired letter.
Then \(F_r(g)=e^{-r^2/M}+o(1)\) for \(r=O(\sqrt M)\).
Larger samples need not give cancellation. For this same example with
\(M=2m\), the full sample contains all \(m\) inversions and
\(F_M(g)=(-1)^m\).

For \(M>1\) the mean number of inversions in the sample is
\(\inv(g)\frac{r(r-1)}{M(M-1)}\), since both ends of an inversion have
to be sampled. At \(M=r=1\) the mean is zero. A Poisson approximation
to the inversion count suggests
\begin{equation}\label{eq:heuristic}
 F_r(g)\approx\exp\!\left\{-\frac{2r^2}{M^2}\inv(g)\right\}.
\end{equation}
Lemma~\ref{lem:block} below confirms \eqref{eq:heuristic} for permutations
that preserve short consecutive blocks. It is false in general. Moving the
first label to the last place creates \(M-1\) inversions, all of them
involving the same label, and \(F_r\ge1-2r/M\). Our main result is that
\eqref{eq:heuristic} still predicts the \emph{number} of permutations with
a given bias.

\subsection{The number of biased permutations}
For \(y>0\) put
\[
 \ph(y)=(1+y)\log(1+y)-y\log y ,\qquad \ph(0)=0.
\]
This function describes permutations with few inversions. A permutation is
determined by its inversion table \((a_1,\ldots,a_M)\), where
\(a_i\in\{0,\ldots,i-1\}\) is the number of earlier entries larger than the
\(i\)-th, and \(\inv(g)=\sum_ia_i\). Dropping the upper limits on the
\(a_i\) shows that at most
\begin{equation}\label{eq:ball}
 \binom{\lfloor yM\rfloor+M}{M}\le e^{M\ph(y)}
\end{equation}
permutations have at most \(yM\) inversions. The left side is at most
\(x^{-yM}(1-x)^{-M}\) for every \(x\in(0,1)\), and \(x=y/(1+y)\) gives the
right side. According to
\eqref{eq:heuristic}, the condition \(|F_r(g)|\ge e^{-H}\) should
correspond to \(\inv(g)\le HM^2/(2r^2)\).

\begin{theorem}[The number of biased permutations]\label{th:sharp}
Let \(r\to\infty\) with \(r\log r=o(M)\). Let \(H\) be bounded below by a
positive constant, with \(H\log r=o(r)\). Then
\begin{equation}\label{eq:sharp}
 \log N_{M,r}(H)=M\ph\!\left(\frac{HM}{2r^2}\right)+o(M).
\end{equation}
More precisely, if \(\nu=r/M+H/r\), the error is
\(O\big(M\sqrt\nu\,\log(1/\nu)+M\sqrt{\nu\log r}\,\big)\), where the
implied constant depends only on the lower bound for \(H\).
\end{theorem}

\begin{cor}[Square-root samples]\label{cor:sqrt}
Fix \(\alpha,\beta>0\), and let \(r=\lfloor\beta\sqrt M\rfloor\). Then
\begin{align}
 \log N_{M,r}(\alpha\log M)
 &=M\ph\!\left(\frac{\alpha\log M}{2\beta^2}\right)
   +O\big(M^{3/4}(\log M)^{3/2}\big)\notag\\
 &=M\log\log M+\Big(1+\log\frac{\alpha}{2\beta^2}\Big)M+o(M).
   \label{eq:main}
\end{align}
If \(G\) is uniform on \(S_M\), then
\begin{equation}\label{eq:tail}
 \log\Prob\{|F_r(G)|\ge M^{-\alpha}\}
 =-M\log M+M\log\log M+\Big(2+\log\frac{\alpha}{2\beta^2}\Big)M+o(M).
\end{equation}
\end{cor}

By Proposition~\ref{prop:family}, at least \(e^{M\ph(y)-o(M)}\) permutations
have at most \(yM\) inversions when \(y=HM/(2r^2)\). Up to a factor
\(e^{o(M)}\), the exceptional set thus has as many elements as the set of
permutations with at most \(HM^2/(2r^2)\) inversions. The two sets are
different, since the decreasing order has \(|F_r|=1\) and \(M(M-1)/2\)
inversions. Theorem~\ref{th:sharp} gives no numerical estimate at ordinary
sizes. For \(r=\lfloor\sqrt M\rfloor\) and \(H=\log M\), the logarithm of the cell
recording formula in Section~\ref{sec:upper} exceeds the main term
for \(256\le M\le10^{13}\) and is smaller for \(M\ge2\cdot10^{13}\).
Section~\ref{sec:values} lists exact values of \(F_r\).

Some condition on \(H\) is needed. The next theorem shows that
\(H\log r=o(r)\) cannot be relaxed beyond \(H\log r\le r\).

\begin{theorem}[Failure for very small biases]\label{th:cutoff}
Let \(r\to\infty\) with \(r\log r=o(M)\), and let \(H=o(r)\) satisfy
\(H\log r/r\to\kappa\in(1,\infty]\). Then
\[
 \liminf\ \frac1M\left(\log N_{M,r}(H)
 -M\ph\!\left(\frac{HM}{2r^2}\right)\right)\ \ge\ \kappa-1-\log\kappa ,
\]
where the right side is read as \(\infty\) for \(\kappa=\infty\).
\end{theorem}

We do not know what happens for \(0<\kappa\le1\). For \(r=O(\sqrt M)\) the
following weaker estimate covers that range as well. Its proof is shorter and
its error is uniform.

\begin{theorem}[A uniform count]\label{th:count}
Fix \(C_0,C_1>0\). As \(r\to\infty\), uniformly for \(r\le C_0\sqrt M\)
and \(1\le H\le C_1r/\log r\),
\begin{equation}\label{eq:count}
 \log N_{M,r}(H)=M\log\!\left(\frac{HM}{r^2}\right)+O_{C_0,C_1}(M).
\end{equation}
\end{theorem}

Table~\ref{tab:lean} summarizes the Lean~4 proofs of the numbered results,
their error terms, the intermediate estimates and the examples.

\subsection{Two inequalities for one permutation}
The upper bounds rest on two estimates that hold for each \(g\) separately.
For an integer \(D\ge1\) define the truncated variation
\[
 V_D(g)=\sum_{i=1}^{M-1}\min\{D,|g(i+1)-g(i)|\},\qquad
 V_D^*(g)=\max\{V_D(g),V_D(g^{-1})\}.
\]
Let \(p_{M,r}=(M)_r/M^r\), where \((M)_r=M(M-1)\cdots(M-r+1)\).

\begin{theorem}[Sign and rank jumps]\label{th:variation}
If \(16\le r\le M/16\) and \(D=\lfloor M/r\rfloor\), then
\begin{equation}\label{eq:variation}
 |F_r(g)|\le \frac{2}{p_{M,r}}\exp\!\left\{
       -\frac1{50}\left(\frac rM\right)^2 V_D^*(g)\right\}.
\end{equation}
In particular, for \(r\ge16\) and \(r^2\le M\le 2r^2\),
\begin{equation}\label{eq:finite}
 |F_r(g)|\le 4\exp\!\left\{-\frac{V_{\lfloor\sqrt M\rfloor}^*(g)}{100M}\right\}.
\end{equation}
\end{theorem}

If \(r\asymp\sqrt M\), a bias of polynomial size forces the average
truncated jump to be \(O(\log M)\) in both directions. Applying the
inverse matters. List the odd ranks in increasing order and then the
even ranks in decreasing order. All jumps are at most two, whereas a
positive fraction of the jumps of the inverse have size comparable to \(M\).

Theorem~\ref{th:variation} loses a constant factor in the exponent. The
second inequality can avoid this. Cut the positions \([M]\) into consecutive
intervals, called \emph{rows}, and the values \([M]\) into consecutive
intervals, called \emph{columns}, as in the matrix of \(g\). The
\emph{cell} \(c\) in row \(i\) and column \(j\) is the set \(P_c\) of
positions in row \(i\) whose values lie in column \(j\). Let
\(\cross c\supseteq P_c\) be the set of positions that lie in row \(i\) or
have their value in column \(j\). Let \(\mu_c\) be the smaller of the number
of inversions and the number of non-inversions of \(g\) among the pairs in
\(P_c\), and put \(\tau_c=2\mu_c/\binom{|P_c|}2\in[0,1]\), with
\(\tau_c=0\) if \(|P_c|\le1\). A set \(T\) \emph{isolates} \(c\) if
\(T\cap\cross c\) consists of exactly two positions, both in \(P_c\). See
Figure~\ref{fig:isolated}.

\begin{theorem}[Sign and isolated pairs]\label{th:isolated}
For every choice of rows and columns, every \(1\le r\le M\) and \(T\)
uniform among the \(r\)-subsets of \([M]\),
\begin{equation}\label{eq:isolated}
 |F_r(g)|\le\E\prod_{c\ \text{isolated by}\ T}(1-\tau_c).
\end{equation}
If \(g\) maps each block \(b\) of a partition of \([M]\) into consecutive
intervals onto itself, and these blocks are used both as rows and as
columns, then the right side of \eqref{eq:isolated} equals
\begin{equation}\label{eq:isoblocks}
 \binom Mr^{-1}[z^r]\prod_b\left((1+z)^{|b|}-2\mu_bz^2\right).
\end{equation}
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=.47\linewidth]{isolated-pairs.pdf}
\caption{The matrix of a permutation of 24 letters with rows and columns of
length four. Filled points form the sample \(T\), with \(r=8\). The dark
cell is isolated. Its row and its column, shown in gray, contain no other
point of \(T\). The dashed cell also contains two points of \(T\), but a
third point lies in its row. The pair in the dark cell can be
replaced by any other pair of the cell without changing any comparison with
the rest of \(T\).}
\label{fig:isolated}
\end{figure}

\paragraph{Finite sizes.}
The constants in Theorem~\ref{th:variation} are poor. The right side of
\eqref{eq:finite} can be below one only if \(V^*_{\lfloor\sqrt M\rfloor}(g)\)
exceeds \(100M\log4\), which is impossible for \(M<139^2=19{,}321\). At
\(M=r^2\), \eqref{eq:variation} says nothing for \(r<60\), and for large
\(r\) it needs an average truncated jump above about~60. At \(M=16{,}384\) and
\(r=128\), permute successive blocks of eight labels alternately by
\(15863724\) and its inverse. To the precision shown, \(|F_r(g)|=0.029\)
and the right side of \eqref{eq:variation} is \(3.06\).
Theorem~\ref{th:isolated} with rows and columns of length 16 gives
\(0.038\), and the heuristic \eqref{eq:heuristic} gives \(0.030\).

\subsection{Method}
For the upper bound in Theorem~\ref{th:sharp} we choose rows and columns
of length \(o(M/r)\), so that a sampled point is usually alone in its row and
in its column. Theorem~\ref{th:variation} shows that the
column of \(g(x)\) changes rarely as \(x\) runs through \([M]\), and
likewise for \(g^{-1}\). It costs \(o(M)\) to record all these changes.
What remains is the pattern of \(g\) inside each cell. By
Theorem~\ref{th:isolated} and a Poisson-type estimate for the number of
isolated pairs, a bias of \(e^{-H}\) leaves room for at most
\((1+o(1))HM^2/(2r^2)\) inversions in total inside the cells, after some
of the patterns have been reversed. The bound \eqref{eq:ball} counts them.

For the lower bound we show that \emph{every} permutation that preserves
sufficiently short blocks satisfies \eqref{eq:heuristic} up to a small
relative error in the exponent, and count those with few inversions.
Theorem~\ref{th:cutoff} comes from adding one long block whose entries are
permuted freely. A sample that meets the long block at most once still sees
no inversions there.

Section~\ref{sec:bernoulli} gives a short proof of the analogue of
Theorem~\ref{th:variation} for independent selection of positions. Examples
there show that it does not imply a bound for a fixed sample size.

\subsection{Consequences}
Section~\ref{sec:applications} applies the count to three problems in which
two orders \(\pi\) and \(\sigma\) interact only through the correlation
\(F_r(\sigma\pi^{-1})\) of their signs. First, let \(X\) be a random order
and \(T\) an independent uniform \(r\)-subset that is made public. We
determine the min-entropy of \(X\) that guarantees that
\(\epsilon_X(T)\) is fair to within \(e^{-H}\), up to an interval of length
at most \((\log2+o(1))M\). Second, we determine with the same accuracy the log size
of the largest family of orders with pairwise correlations below
\(e^{-H}\). Third, for \(r\asymp\sqrt M\) we find the number of noisy signs
needed to detect an unknown order from a large known family.

\subsection{Related work}\label{sec:prior}
Janson, Nakamura and Zeilberger \cite[Remark 2.7]{JNZ} study the
unnormalized sign sum. They give the exact triple variance and the
degree \(r+1\) of the variance polynomial for fixed \(r\ge3\).
Even-Zohar \cite[p.~4]{EZbrief} records the normalization in
\eqref{eq:F} and studies the alternating component of a random pattern
profile in \cite{EZ}. The statistic also fits the symmetric rank
covariance framework of Weihs, Drton and Meinshausen
\cite[Definition 3]{WDM}. Take the full symmetric group and the indicator
of strict increase in each coordinate. For points without ties each
alternating sum has exactly one nonzero term, and the product of the two
signs gives the relative sign.

Louchard and Prodinger \cite[\S4]{LP} find the exponent \(\ph\) for the
number of permutations of \(n\) letters with \(\alpha n\) inversions by the
saddle point method. Claesson, Frankl\'in and Steingr\'imsson \cite{CFS} give
generating functions for the permutations of \(n\) letters with exactly
\(n-i\) inversions, \(i\ge0\). We need only \eqref{eq:ball} and a lower bound
within short blocks, and prove both.

The large deviation principle for random permutations of Borga, Das,
Mukherjee and Winkler \cite{BDMW} operates at speed \(M\) in the space of
permutons. Even a rate of infinity on that scale would not resolve the
terms in \eqref{eq:tail}. A related counting scale occurs in Fishelson and
Gunby \cite[Theorem 2.3]{FG} for few occurrences of a fixed pattern, and in
He and Kwan \cite[Lemma 4.2]{HK} for structured partial maps in a
decomposition based on shifts. Section~\ref{sec:examples} shows why few
occurrences of a fixed pattern cannot be assumed here. Schein
\cite[Theorem 2]{Schein} counts the permutations in which all patterns of a
fixed length are almost equally frequent, which is the opposite extreme.

The uncapped sum of successive rank differences appears in Chatterjee's
rank correlation \cite{Chatterjee}. Lehtonen
\cite[Theorems 5.2 and 5.4]{Lehtonen} studies exact restrictions on the
group containing every induced pattern. In the alternating case this means
\(F_r=1\). Theorem~\ref{th:variation} concerns a bias that can tend to
zero, and truncation lets it tolerate a small number of jumps of arbitrary
length.

Equivalently, \(F_r\) is the difference of even and odd induced edge-count
probabilities in the inversion graph of \(g\). Jerrum and Meeks \cite{JM}
study the associated counting problems on graphs. In this notation
\(F_r(g)\) is the probability generating function of the edge count at
\(-1\). Kwan, Sah, Sauermann and Sawhney \cite[Lemma 8.1]{KSSS} bound the
characteristic function of that count on an interval of frequencies for
Ramsey graphs when \(r/M\) stays away from zero and one. Here \(r/M\to0\), and an inversion graph always has
a clique or an independent set of size at least \(\sqrt M\). Indeed, the
lengths of the longest increasing and decreasing subsequences ending at
each position form distinct pairs.

There is also an interpretation in Ai's inversion walk on tournaments
\cite{Ai}. Encode orientations by bits and use the character that
multiplies the signs on the inversion edges of \(g\). Reversing all edges
inside \(T\) multiplies this character by \(\epsilon_g(T)\), so its
eigenvalue for a uniform \(r\)-set is \(F_r(g)\). Ai describes the state
space of the restricted walk and asks about mixing at fixed subset size
\cite[\S7, item (2)]{Ai}. Our estimates concern only characters coming from
permutations and do not determine the mixing time.

\section{Sign bias and rank jumps}\label{sec:jumps}
This section proves Theorem~\ref{th:variation}. Duplicating part of an
independent sample turns sign bias into a constraint on how often a binary
sequence can change. Randomizing the duplicated length makes counts on
disjoint intervals independent. Long rank jumps can overlap, so we group
them by their upper endpoints and expose only the information needed for
each group.

Fix \(g\), write \(p=p_{M,r}\), and for \(x,w\in[M]\) put
\[
 K(x,w)=\sgn\big((x-w)(g(x)-g(w))\big),\qquad \sgn(0)=0.
\]
For a list \(A\) define \(U(A)\) to be the product of \(K\) over
unordered pairs of slots, with empty product one. For an auxiliary
list \(W\) of marks define
\[
 f_W(x)=\prod_{w\in W}K(x,w),\qquad
 \overline f_W=M^{-1}\sum_{x=1}^M f_W(x).
\]
All random lists in this section have independent uniform entries
drawn with replacement. Because \(K(x,x)=0\), a list \(R\) of
length \(r\) has \(\E U(R)=pF_r(g)\). Repetitions in the auxiliary
list will be counted with multiplicity.

\begin{lemma}[Duplication]\label{lem:dup}
For every integer \(0\le b<r\), put \(m=r-b\) and take \(W\) of
length \(2b\). Then
\[
 |p F_r(g)|^2\le \E |\overline f_W|^m .
\]
\end{lemma}
\begin{proof}
Split \(R\) into independent lists \(A,B\) of lengths \(m,b\).
Let \(B'\) be an independent copy of \(B\) and \(W=B\Vert B'\)
their concatenation. By Cauchy--Schwarz in \(A\) and \(|U(A)|\le1\),
\begin{align*}
 |pF_r(g)|^2
 &\le \E_A\left(\E_B\, U(B)\prod_{x\in A} f_B(x)\right)^2\\
 &=\E_{B,B'} U(B)U(B')(\overline f_W)^m
 \le \E |\overline f_W|^m .
\end{align*}
The equality expands the square before averaging the \(m\)
independent entries of \(A\). Compare the graph duplication
inequality of Lov\'asz \cite[Corollary 2.11]{Lovasz}.
\end{proof}

For a given list \(W\), write \(t(x)\) for the parity of the number
of marks strictly before \(x\) in position order, and \(q(v)\) for
the parity of the number whose value is strictly below \(v\). Thus
at each unmarked position \(x\),
\begin{equation}\label{eq:prefix}
 f_W(x)=(-1)^{t(x)+q(g(x))}.
\end{equation}
A mark contributes a minus sign exactly when the two comparisons
disagree. At a marked position the product is zero. Write \(Z\) for
the number of changes in the sequence \(q(g(1)),\ldots,q(g(M))\).

\begin{lemma}[Changes of parity]\label{lem:changes}
For every \(W\), \(Z\le 2M(1-|\overline f_W|)\).
If the number of marks is Poisson of mean \(r\ge16\), then
\begin{equation}\label{eq:poisson}
 |p F_r(g)|^2\le4\,\E e^{-\lambda Z},
 \qquad \lambda=\frac{r}{8M}.
\end{equation}
\end{lemma}
\begin{proof}
Choose a majority sign among the nonzero products, breaking ties
arbitrarily. Let \(u\) count positions of the other sign and \(v\)
the marked positions. Then \(M(1-|\overline f_W|)=2u+v\).
Two adjacent unmarked positions of the majority sign have the
same \(t\) and hence the same \(q\) in \eqref{eq:prefix}. Each
change therefore touches one of the \(u+v\) other positions.
There are at most \(2(u+v)\) such adjacent pairs, even if all positions
are marked.

Let \(P\sim\mathrm{Poisson}(r)\), and conditional on \(P\) take that
many marks. On \(E=\{P\text{ even},\,P\le3r/2\}\) apply
Lemma~\ref{lem:dup} with \(b=P/2\). The left side is independent of
this choice and \(m\ge r/4\), so
\[
 |\overline f_W|^m
 \le \exp\!\left[-(r/4)(1-|\overline f_W|)\right]\le e^{-\lambda Z}.
\]
The even probability is \((1+e^{-2r})/2\). Chebyshev's inequality
gives \(\Prob(E)\ge1/2-4/r\ge1/4\). Average conditionally on \(E\),
then bound the conditional mean of the nonnegative exponential by
its unconditional mean divided by \(\Prob(E)\).
\end{proof}

Only the auxiliary list was randomized in length. In the
unconditional expectation in \eqref{eq:poisson}, the mark counts at
different ranks are independent Poisson variables of mean \(r/M\).
This follows by splitting a Poisson variable into \(M\) equally
likely categories.

\begin{proof}[Proof of Theorem~\ref{th:variation}]
For the adjacent positions \(i,i+1\) write \(a_i<a_i'\) for their two
ranks, and \(\ell_i=\min(D,a_i'-a_i)\), so that \(V_D(g)=\sum_i\ell_i\).
The pair contributes one to \(Z\) precisely when the integer interval
\([a_i,a_i')\) contains an odd number of marks.

Partition the \(M-1\) pairs into \(J=2D\) classes, allowing empty
classes. Use \(a_i'\bmod D\) and the first or second occurrence of
\(a_i'\) as the larger rank, in position order. There are at most two such
occurrences, since each position has at most two neighbors.
In one class process the pairs in order of increasing \(a_i'\).
For each pair reveal all counts at ranks strictly less than
\(a_i'-\ell_i\). All previous intervals in the class have upper endpoint
at most \(a_i'-D\), so their contributions have been determined. The last
\(\ell_i\) ranks, in \([a_i'-\ell_i,a_i')\), remain unexposed.

\begin{figure}[ht]
\centering
\includegraphics[width=.96\linewidth]{parity-windows.pdf}
\caption{Three jumps in one class with \(D=4\). Upper endpoints
\(6,10,14\) are congruent modulo four. Gray portions can overlap
earlier jumps. Each dark portion supplies independent new mark
counts when its row is processed. The right endpoint is excluded.}
\label{fig:windows}
\end{figure}

The exposed counts determine which parity in the fresh interval
produces a change. Its conditional probability is therefore at least
the probability of odd parity in that interval,
\[
 \frac{1-e^{-2r\ell_i/M}}{2}\ \ge\ \frac25\,\frac{r\ell_i}{M}.
\]
Here \(r\ell_i/M\le1\), and concavity gives the inequality.
Let \(Z_j\) count the changes in class \(j\). Each conditional
factor in \(\E\exp(-\lambda J Z_j)\) is at most
\(\exp[-(1-e^{-\lambda J})(2/5)r\ell_i/M]\).
Since \(r\le M/16\), we have \(\lambda J=rD/(4M)\ge15/64\)
and \(1-e^{-\lambda J}\ge1/5\). Iterating within each class and
then applying H\"older's inequality across classes gives
\begin{align*}
 \E e^{-\lambda Z}
 &\le \prod_{j=1}^{J}\big(\E e^{-\lambda J Z_j}\big)^{1/J}\\
 &\le \exp\!\left[-\frac{2r}{25MJ}V_D(g)\right]
 \le \exp\!\left[-\frac{r^2}{25M^2}V_D(g)\right],
\end{align*}
since \(J\le2M/r\). No independence between classes is required.

Apply \eqref{eq:poisson} and take square roots. The pattern of
\(g^{-1}\) on \(g(T)\) is the inverse of the pattern of \(g\) on
\(T\), with the same sign. Thus \(F_r(g^{-1})=F_r(g)\), proving
\eqref{eq:variation}. In the stated square-root range \(M\ge r^2\ge16r\).
A union bound gives \(p\ge1-\binom r2/M\ge1/2\), and
\(D\ge\lfloor\sqrt M\rfloor\), \(r^2/M\ge1/2\).
This proves~\eqref{eq:finite}.
\end{proof}

\section{Cancellation inside isolated pairs}\label{sec:isolated}

\subsection{Proof of Theorem~\ref{th:isolated}}
Let \(T\) be a uniform \(r\)-subset. Condition on the number of points of
\(T\) in each cell, which determines the isolated cells, and on
\(T\cap P_c\) for every cell \(c\) that is not isolated. The pairs in the
isolated cells are then independent, and each is uniform among the pairs
of its cell. Let \(x\) be a point of \(T\) in an isolated cell and let
\(x'\in T\) lie outside that cell. Then \(x\) and \(x'\) lie in different
rows and in different columns, so their cells alone decide whether
\(\{x,x'\}\) is an inversion. Hence \(\epsilon_g(T)\) is a sign
determined by the conditioning times the product of the signs of the
isolated pairs. The sign of a uniform pair in \(P_c\) has mean
\(\pm(1-\tau_c)\). This proves \eqref{eq:isolated}.

In the second statement the non-empty cells are the blocks, and
\(\cross b=P_b=b\). So \(T\) isolates \(b\) exactly when \(|T\cap b|=2\).
Without the factors \(1-\tau_b\) the subsets of \(b\), counted by size,
have generating function \((1+z)^{|b|}\). The factor changes the
coefficient of \(z^2\) from \(\binom{|b|}2\) to
\(\binom{|b|}2(1-\tau_b)=\binom{|b|}2-2\mu_b\). \hfill\(\square\)

\medskip
The condition on the whole row and column cannot be dropped. If \(T\) has
a third point in the row or the column of \(c\), then replacing the pair in
\(P_c\) can also change comparisons with that point.

\subsection{Independent selection}
Call the rows and the columns \emph{lines}, and regard each line as a
set of positions. The position \(x\) lies in the row containing \(x\) and
in the column containing \(g(x)\). Suppose that every line has at most
\(s\) elements. Let \(T'\) contain each position independently with
probability \(\rho\), where \(\rho s\le\eta\) for some
\(\eta\in(0,1/10]\). Let \(\xi_c\) be independent variables with
\(\Prob(\xi_c=1)=\tau_c\) and \(\Prob(\xi_c=0)=1-\tau_c\), independent of
\(T'\). Put \(\mathcal A_c=\{T'\text{ isolates }c\text{ and }\xi_c=1\}\),
so that
\begin{equation}\label{eq:wc}
 w_c=\Prob(\mathcal A_c)=2\mu_c\,\rho^2(1-\rho)^{|\cross c|-2}.
\end{equation}
Given \(T'\), the product of \(1-\tau_c\) over the cells isolated by
\(T'\) is the probability that no \(\mathcal A_c\) occurs. Two cells in
one line cannot both be isolated, so their events are dependent if
both have positive probability. The next
lemma shows that the dependence costs very little.

\begin{lemma}[Lower tail]\label{lem:lowertail}
For every set \(S\) of cells, the probability that no \(\mathcal A_c\)
with \(c\in S\) occurs is at most
\(\exp\{-e^{-10\eta^3}\sum_{c\in S}w_c\}\).
\end{lemma}
\begin{proof}
If \(\rho=0\), both sides equal one. Assume \(\rho>0\) and discard
the cells with \(w_c=0\). For a set \(S\) of cells let
\(\mathcal Z_S\) be the event that no \(\mathcal A_c\) with \(c\in S\)
occurs. It contains the event \(T'=\varnothing\), and since \(0<\rho<1\)
each prescribed selection on a region has positive probability.
We first show that for all \(S\) and all
\(u\subseteq Y\subseteq[M]\),
\begin{equation}\label{eq:decouple}
 \Prob(\mathcal Z_S\mid T'\cap Y=u)\le e^{4\eta^2|u|}\,
 \Prob(\mathcal Z_S\mid T'\cap Y=\varnothing).
\end{equation}
Use induction on \(|S|\). The case \(S=\varnothing\) is trivial. Let
\(S_0\) be the set of cells \(c\in S\) with \(\cross c\cap u=\varnothing\).
The event \(\mathcal Z_{S_0}\) depends on \(T'\) only through positions
outside \(u\), so
\[
 \Prob(\mathcal Z_S\mid T'\cap Y=u)
 \le\Prob(\mathcal Z_{S_0}\mid T'\cap Y=u)
 =\Prob(\mathcal Z_{S_0}\mid T'\cap Y=\varnothing).
\]
Every cell of \(S\setminus S_0\) lies in the row or the column of a point
of \(u\), and hence in one of at most \(2|u|\) lines. Add these cells to
\(S_0\) one line at a time. Consider a line \(G\) whose addition enlarges
the current set \(S'\), so that \(S'\subsetneq S\). If one of the newly
added events \(\mathcal A_c\) occurs, then \(T'\cap G\) is a pair \(e\) of
positions in a common cell. There are at most \(s^2/2\) such pairs in
\(G\). Given \(T'\cap Y=\varnothing\), a fixed pair
\(e\subseteq G\setminus Y\) equals \(T'\cap G\) with probability at most
\(\rho^2\). By \eqref{eq:decouple} for \(S'\) and the region \(Y\cup G\),
\begin{align*}
 \Prob(\mathcal Z_{S'}\mid T'\cap(Y\cup G)=e)
 &\le e^{8\eta^2}\,
   \Prob(\mathcal Z_{S'}\mid T'\cap(Y\cup G)=\varnothing)\\
 &\le\frac{e^{8\eta^2}}{1-\eta}\,
   \Prob(\mathcal Z_{S'}\mid T'\cap Y=\varnothing).
\end{align*}
The last step uses
\(\Prob(T'\cap G\setminus Y=\varnothing)\ge(1-\rho)^s\ge1-\eta\).
Therefore, given \(\mathcal Z_{S'}\) and \(T'\cap Y=\varnothing\), some
newly added \(\mathcal A_c\) occurs with probability at most
\[
 \frac{s^2}2\,\rho^2\,\frac{e^{8\eta^2}}{1-\eta}\le\eta^2 .
\]
Multiplying over at most \(2|u|\) lines gives
\(\Prob(\mathcal Z_S\mid T'\cap Y=\varnothing)\ge(1-\eta^2)^{2|u|}\,
\Prob(\mathcal Z_{S_0}\mid T'\cap Y=\varnothing)\), and
\eqref{eq:decouple} follows from \(-\log(1-x)\le2x\) on \([0,1/2]\).

Now let \(c\notin S\). Suppose that \(T'\cap\cross c\) is either empty or a
pair contained in \(P_c\). In both cases no other cell in the row or the
column of \(c\) is isolated. For a cell \(c'\) in another row and another
column, \(\cross{c'}\) does not meet \(P_c\), and the positions of
\(\cross{c'}\cap\cross c\) are not in \(T'\). Hence
\(\Prob(\mathcal Z_S\mid\mathcal A_c)
=\Prob(\mathcal Z_S\mid T'\cap\cross c=\varnothing)\).
Averaging \eqref{eq:decouple} with \(Y=\cross c\) and using
\(|\cross c|\le2s\),
\begin{align*}
 \Prob(\mathcal Z_S)
 &\le\E\big[e^{4\eta^2|T'\cap\cross c|}\big]\,
   \Prob(\mathcal Z_S\mid T'\cap\cross c=\varnothing)\\
 &\le\exp\{2s\rho(e^{4\eta^2}-1)\}\,\Prob(\mathcal Z_S\mid\mathcal A_c)
 \le e^{10\eta^3}\,\Prob(\mathcal Z_S\mid\mathcal A_c).
\end{align*}
So \(\Prob(\mathcal A_c\mid\mathcal Z_S)\ge e^{-10\eta^3}w_c\). Order the
cells of the given set and multiply the conditional probabilities
\(1-\Prob(\mathcal A_c\mid\mathcal Z_S)\), where \(S\) is the set of
earlier cells.
\end{proof}

\subsection{A fixed sample size}
\begin{prop}[Finite form]\label{prop:fixed}
Let \(r\le M/11\), \(1/r\le\eps\le1/(10e^2)\) and \(0<\eta\le1/10\), and
suppose that every line has at most \(s\le\eta M/r\) elements. Put
\(\rho=(1-\eps)r/M\), define \(w_c\) by \eqref{eq:wc}, and let
\(\Lambda=\sum_cw_c\) over all cells. Then
\begin{equation}\label{eq:fixed}
 |F_r(g)|\le3e^{-\eps^2r/3}+e^{-\Lambda/\eta}
 +\exp\{-e^{-10\eta^3}(1-\eta)\Lambda\}.
\end{equation}
\end{prop}
\begin{proof}
Let \(v_1,v_2,\ldots\) be independent uniform positions, independent of
\(T'\) and the \(\xi_c\). If \(|T'|\le r\), form \(T\) by adding to \(T'\)
the first \(r-|T'|\) distinct positions of this sequence that are not in
\(T'\). If \(|T'|>r\), let \(T\) be a uniform \(r\)-subset of \(T'\). By
symmetry \(T\) is a uniform \(r\)-subset of \([M]\).

Put \(m=\lceil4\eps r\rceil\le5\eps r\) and
\(T^+=\{v_1,\ldots,v_m\}\). By Chernoff bounds
\((1-2\eps)r\le|T'|\le r\) fails with probability at most
\(2e^{-\eps^2r/3}\). If it holds, each draw repeats an earlier one or
lies in \(T'\) with conditional probability at most \((r+m)/M\le1/10\). So
fewer than \(2\eps r\) of the \(m\) draws are new and outside \(T'\) with
probability at most \(2^m10^{-m/2}\le e^{-\eps^2r/3}\). Outside these
events \(T'\subseteq T\subseteq T'\cup T^+\), and every cell \(c\)
isolated by \(T'\) with \(\cross c\cap T^+=\varnothing\) is isolated by
\(T\). Apply Theorem~\ref{th:isolated}, and then Lemma~\ref{lem:lowertail}
conditionally on \(T^+\) to the cells with
\(\cross c\cap T^+=\varnothing\). This gives
\[
 |F_r(g)|\le3e^{-\eps^2r/3}+\E\exp\{-e^{-10\eta^3}\Lambda^+\},\qquad
 \Lambda^+\ge\Lambda-\sum_{k\le m}X_k,
\]
where \(X_k\) is the sum of \(w_c\) over the cells in the row or the column
of \(v_k\).

Since \(2\mu_c\le\binom{|P_c|}2\), the \(w_c\) in one line add to at most
\(\rho^2s^2/2\le\eta^2/2\), and \(0\le X_k\le\eta^2\). A given line
contains \(v_k\) with probability at most \(s/M\), so
\(\E X_k\le2s\Lambda/M\le2\eta\Lambda/r\) and
\(\sum_{k\le m}\E X_k\le10\eps\eta\Lambda\). The \(X_k\) are independent.
A Chernoff bound gives
\[
 \Prob\Big(\sum_{k\le m}X_k\ge\eta\Lambda\Big)
 \le(10e\eps)^{\Lambda/\eta}\le e^{-\Lambda/\eta},
\]
which proves \eqref{eq:fixed}.
\end{proof}

\section{The upper bound}\label{sec:upper}
We prove the upper bound in Theorem~\ref{th:sharp} with its error term.
Fix \(H_0>0\) and let \(H\ge H_0\). Implied constants in this section depend
only on \(H_0\). Put
\[
 \nu=\frac rM+\frac Hr,\qquad y=\frac{HM}{2r^2}.
\]
We use that \(\ph\) is increasing and concave with
\(\ph'(y)=\log(1+1/y)\le1/y\). Consequently
\begin{equation}\label{eq:phi}
 \ph((1+z)y)\le\ph(y)+z\quad(z\ge0),\qquad
 \ph(y)=\log(1+y)+y\log(1+1/y)\le1+\log(1+y).
\end{equation}
Assume that \(r\ge2\) and that \(\nu\log r\) is smaller than a suitable
constant depending on \(H_0\). Since \(\nu\ge H_0/r\) and \(\nu\ge r/M\),
this makes \(r\) and \(M/r\) as large as we need, and in particular
\(16\le r\le M/16\). Put
\[
 \eta=\sqrt{\nu\log r}\le\frac1{10},\qquad s=\lfloor\eta M/r\rfloor .
\]
Then \(\log(1/\eta)=O(\log r)\). Also
\(\eta M/r\ge\sqrt{(M/r)\log r}\ge1\), so \(s\ge\eta M/(2r)\).

Let \(|F_r(g)|\ge e^{-H}\).

\paragraph{Choosing rows and columns.}
Since \(\log(1/p_{M,r})\le r^2/M\), Theorem~\ref{th:variation} gives
\[
 V_D^*(g)\le50\Big(\frac Mr\Big)^2(H+1)+50M,\qquad
 D=\lfloor M/r\rfloor .
\]
Cut the values into intervals of length \(s\) with a uniformly random
shift. Two values at distance \(j\) are separated with probability
\(\min\{1,j/s\}\le\min\{D,j\}/s\), because \(s\le D\). So the
expected number of \(x<M\) for which \(g(x)\) and \(g(x+1)\) lie in
different columns is at most \(V_D(g)/s\le Q\), where
\[
 Q=\frac{100}\eta\left(\frac{(H+1)M}r+r\right)
  =O\!\left(\frac{\nu M}{\eta}\right).
\]
Choose a shift with at most \(Q\) changes of column. Apply the same
argument to \(g^{-1}\) to choose the rows, so that the row containing
\(g^{-1}(v)\) changes at most \(Q\) times as \(v\) runs through \([M]\).

\paragraph{Recording the cells.}
Describe \(g\) by the two shifts, the sequence of columns of
\(g(1),\ldots,g(M)\), the sequence of rows of
\(g^{-1}(1),\ldots,g^{-1}(M)\), and the pattern of \(g\) in each cell. The
two sequences determine the set of positions and the set of values of every
cell, so these data determine \(g\). There are at most \(3r/\eta\) rows and
as many columns. For small \(\nu\log r\) we have \(Q\le M\), and the shifts and
the two sequences take at most
\[
 M^2\left[\Big(\frac{eM}Q\Big)^Q\Big(\frac{3r}\eta\Big)^{Q+1}\right]^2
\]
values. Since \(M/Q\le r\) and \(\log M\le\sqrt M\le M\sqrt\nu\), the
logarithm is \(O(Q\log r+\log M)=O(M\sqrt{\nu\log r})\). The cell containing \(x\)
changes only when the row or the column changes, so the number of
non-empty cells is at most
\(3r/\eta+Q=O(\nu M/\eta)=O(M\sqrt{\nu\log r})\).

\paragraph{Counting the patterns.}
Apply Proposition~\ref{prop:fixed} with
\(\eps=\sqrt{3(H+\log(6/\eta))/r}=O(\sqrt{\nu\log r})\), which is between
\(1/r\) and \(1/(10e^2)\) for small \(\nu\log r\). The first term
in \eqref{eq:fixed} is then \(\frac\eta2e^{-H}\). Suppose that
\(\Lambda\ge H\). As \(H\ge H_0\), the second term is at most
\(e^{-H}e^{-H_0(1/\eta-1)}\le\frac\eta2e^{-H}\) for small \(\eta\). So the
third term is at least \((1-\eta)e^{-H}\), which gives
\[
 \Lambda\le e^{10\eta^3}(1-\eta)^{-1}\big(H-\log(1-\eta)\big)
 =(1+O(\eta))H .
\]
This also holds if \(\Lambda<H\). On the other hand \(|\cross c|\le2s\) and
\((1-\rho)^{2s}\ge1-2\eta\), so
\(\Lambda\ge2\rho^2(1-2\eta)\sum_c\mu_c\) with \(\rho=(1-\eps)r/M\).
Therefore
\begin{equation}\label{eq:mubound}
 \sum_c\mu_c\le E,\qquad
 E=\big(1+O(\sqrt{\nu\log r})\big)\,yM .
\end{equation}
For each non-empty cell record whether the inversions or the non-inversions
are fewer, at a cost of one bit, and reverse the pattern in the second
case. The new patterns have at most \(E\) inversions in total.
Their inversion tables, written one after another, form a vector of
\(M\) nonnegative integers with sum at most \(E\). By \eqref{eq:ball} and
\eqref{eq:phi} the number of such vectors is at most
\[
 \binom{\lfloor E\rfloor+M}M\le e^{M\ph(E/M)}
 \le\exp\big\{M\ph(y)+O(M\sqrt{\nu\log r})\big\}.
\]
Together with the cost of the other data this proves
\begin{equation}\label{eq:upper}
 \log N_{M,r}(H)\le M\ph(y)+O(M\sqrt{\nu\log r}).
\end{equation}

\section{Permutations that preserve short blocks}\label{sec:blocks}
Partition \([M]\) into consecutive intervals, called blocks. Say that \(g\)
\emph{preserves} the blocks if it maps each of them onto itself. All
inversions then lie inside blocks.

\subsection{The bias of one such permutation}

\begin{lemma}[Block deletion]\label{lem:block}
Let \(d\) be a positive integer. If \(g\) preserves blocks of size
at most \(d\) and \(rd\le M/16\), then
\begin{equation}\label{eq:block}
 F_r(g)\ge \exp(-2r^2d/M).
\end{equation}
There is also a uniform expansion. With an absolute implied constant,
\begin{equation}\label{eq:expansion}
 \log F_r(g)=-\frac{2r(r-1)}{M^2}\inv(g)
             +O\!\left(\frac{r^3d}{M^3}\inv(g)\right).
\end{equation}
\end{lemma}
\begin{proof}
Let \(A_k=\sum_{|T|=k}\epsilon_g(T)\), including \(A_0=1\).
We prove, simultaneously over all ambient sizes and such partitions,
that whenever \(kd\le M/16\),
\begin{equation}\label{eq:ind}
 k A_k\ \ge\ M(1-3t_k)A_{k-1}\ \ge\ (2M/3)A_{k-1}>0,
 \qquad t_k=\frac{(k-1)d}{M-d}.
\end{equation}
For \(k=1\) this follows from \(A_1=M\). Assume it for all smaller
positive \(k\). Fix \(x\), delete its entire block of size \(b\le d\),
and let \(B_j\) be the signed sums on the remaining \(M-b\) positions
after relabeling. Since \((k-1)d\le(M-b)/16\), induction gives
\(B_{k-1}>0\) and, for \(0\le j\le k-1\),
\[
 0<\frac{B_{k-1-j}}{B_{k-1}}\le
 \left(\frac{3(k-1)}{2(M-d)}\right)^j.
\]

Let \(C_x\) be the signed sum over \(k\)-sets containing \(x\).
Expand \(A_{k-1}\) and \(C_x\) according to the number \(j\) of
points taken in the deleted block, excluding the mandatory \(x\)
in the second expansion. Signs factor between blocks. Both constant
terms are \(B_{k-1}\), since a singleton has sign \(+1\). For
\(j\ge1\) the absolute contribution in either expansion is at most
\(\binom dj B_{k-1-j}\). Thus each sum differs from \(B_{k-1}\)
by at most
\[
 B_{k-1}\sum_{j=1}^{k-1}\binom dj
 \left(\frac{3(k-1)}{2(M-d)}\right)^j
 \le B_{k-1}\big(e^{3t_k/2}-1\big).
\]
We have \(0\le t_k\le1/16\) since
\((k-1)d\le M/16-d\le(M-d)/16\). Hence both sums are positive and
\(C_x/A_{k-1}\ge 2e^{-3t_k/2}-1\ge1-3t_k\).
Summing \(C_x\) over all \(x\) gives \(kA_k\), proving \eqref{eq:ind}.

After division by the binomial coefficients, consecutive means
have ratio at least \(1-3t_k\), with \(F_0=1\).
For \(0\le t\le1/16\), \(\log(1-3t)\ge-4t\), so
\[
 \log F_r(g)\ge -4\sum_{k=1}^r t_k
 =-\frac{2r(r-1)d}{M-d}\ge -\frac{2r^2d}{M}.
\]
The last step uses \(rd\le M\).

To prove \eqref{eq:expansion}, fix \(2\le k\le r\), put
\(t=t_k\), and let \(N_x\) be the set of inversion neighbors of
\(x\), all in its block. Write \(W_x\) for the sum of
\(\epsilon_g(T)\) over \((k-1)\)-sets omitting \(x\) with
\(|T\cap N_x|\) odd. Inserting \(x\) reverses the sign exactly
on those sets. Thus
\[
 kA_k=(M-k+1)A_{k-1}-2\sum_x W_x .
\]
In the expansion of \(W_x\) by the number \(j\) of points in the
block of \(x\), the term for \(j=1\) is \(|N_x|B_{k-2}\).
If \(|N_x|>0\), there are at most
\(|N_x|\binom{d-2}{j-1}\) choices inside the block for \(j\ge2\),
by marking one neighbor. By \eqref{eq:ind} on the remaining
positions,
\[
 \frac{B_{k-1-j}}{B_{k-2}}\le
 \left(\frac{3(k-1)}{2(M-d)}\right)^{j-1},\qquad 1\le j\le k-1.
\]
The absolute sum of the terms for \(j\ge2\) is therefore at most
\(|N_x|B_{k-2}(e^{3t/2}-1)\). For \(N_x=\varnothing\) we have
\(W_x=0\).

Put \(u=e^{3t/2}-1\) and \(v=(1+u)/(1-u)\).
At step \(k-1\), the signed sum for each mandatory position and
\(A_{k-2}\) both lie between \((1-u)B_{k-2}\) and
\((1+u)B_{k-2}\), using the deletion for that position.
This follows from \(t_{k-1}\le t\), and holds trivially for \(k=2\).
Taking ratios and summing over positions yields
\[
 v^{-1}\le \frac{(k-1)A_{k-1}}{M A_{k-2}}\le v.
\]
Also \(W_x\) lies between \(v^{-1}|N_x|A_{k-2}\) and
\(v|N_x|A_{k-2}\). Thus, since \(\sum_x|N_x|=2\inv(g)\),
\[
 \frac{F_k(g)}{F_{k-1}(g)}
 =1-\frac{4(k-1)\inv(g)}{M^2}\,\xi_k,\qquad
 v^{-2}\le\xi_k\le\frac{M}{M-k+1}v^2 .
\]
In particular \(\xi_k=1+O(t)\) uniformly, since \(u=O(t)\),
\(u<1/10\), and \((k-1)/M\le t\). The subtracted quantity is \(O(t)\)
since \(\inv(g)\le M(d-1)/2\), and the ratio is at least \(13/16\).
Taking logarithms therefore preserves the relative \(O(t)\) error
in the correction. Summing over \(k\) proves \eqref{eq:expansion}.
\end{proof}

For the adjacent exchanges in the introduction, \(\inv(g)=\lfloor M/2\rfloor\).
With \(d=2\) and \(32r\le M\), \eqref{eq:expansion} gives
\(\log F_r=-r(r-1)/M+O(r^3/M^2)\), hence \(F_r=e^{-r^2/M}+o(1)\)
for \(r=O(\sqrt M)\).

\subsection{A large family and the lower bound}

\begin{prop}[Many biased permutations]\label{prop:family}
There is an absolute constant \(\nu_0>0\) with the following property. Let
\(r\ge64\), \(H>0\) and \(\nu=r/M+H/r\le\nu_0\). There are a
positive integer \(d\le M/(16r)\), a partition of \([M]\) into blocks of size
at most \(d\), and a set \(\mathcal S_{M,r}(H)\) of permutations that
preserve these blocks such that
\begin{equation}\label{eq:family}
 \log|\mathcal S_{M,r}(H)|\ge
 M\ph\!\left(\frac{HM}{2r^2}\right)-O\big(M\sqrt\nu\,\log(1/\nu)\big)
\end{equation}
with an absolute implied constant. Every \(g\in\mathcal S_{M,r}(H)\) has
\(\inv(g)\le HM^2/(2r^2)\) and \(F_r(g)\ge e^{-H}\). If
\(g,g'\in\mathcal S_{M,r}(H)\), then \(F_r(g^{-1}g')\ge e^{-2H}\).
\end{prop}
\begin{proof}
Write \(y=HM/(2r^2)\) and put
\[
 \omega=\lceil\log(1/\nu)\rceil,\quad
 \omega'=\lceil\nu^{-1/2}\rceil,\quad
 L=\lceil\omega(1+y)\rceil,\quad d=\omega'L .
\]
For small \(\nu\) we have \(L\le2\omega(1+y)\), and so
\[
 \frac{rd}M\le2\omega\omega'\,\frac rM(1+y)
 \le2\omega\omega'\nu=O\big(\sqrt\nu\,\log(1/\nu)\big)\le\frac1{16}.
\]
Use blocks of length \(d\) and a possible shorter last block. By
\eqref{eq:expansion} there is an absolute constant \(C\) such that, with
\(\zeta=C\omega\omega'\nu\), every permutation \(g\) preserving the blocks
satisfies \(-\log F_r(g)\le(1+\zeta)\frac{2r^2}{M^2}\inv(g)\). Let
\(\mathcal S\) consist of those with \(\inv(g)\le(1-\zeta)yM\). Then
\(-\log F_r(g)\le(1-\zeta^2)H\le H\) for \(g\in\mathcal S\). If
\(g,g'\in\mathcal S\), then \(g^{-1}g'\) preserves the blocks and has at
most \(\inv(g)+\inv(g')\le2(1-\zeta)yM\) inversions, so
\(F_r(g^{-1}g')\ge e^{-2H}\).

It remains to bound \(|\mathcal S|\) from below. If \(y<24/\omega'\), then
\(\ph(y)\le y\log(e(1+1/y))=O(\log\omega'/\omega')\), and the identity
alone suffices for \eqref{eq:family}. Assume \(y\ge24/\omega'\). Use the
inversion table within each block. For the \(i\)-th position of a block let
\(a_i\in\{0,\ldots,i-1\}\) be the number of earlier entries of the block
that are larger. All such vectors occur, and \(\inv(g)\) is the sum of all
entries. We allow
\[
 0\le a_i\le(i-1)/\omega\quad(i\le L),\qquad
 0\le a_i<L\quad(i>L).
\]

\emph{Entries with \(i\le L\).} There are at most \(M/d+1\) blocks, and
\(L(M/d+1)\le2M/\omega'\). These entries contribute at most
\((M/d+1)L^2/(2\omega)\le2(1+y)M/\omega'\) inversions. The entry \(a_i\)
takes \(\lceil i/\omega\rceil\) values. For \(1\le b\le L\),
\[
 \sum_{i\le b}\log\lceil i/\omega\rceil\ge b\log\frac b{e\omega},\qquad
 \ph(y)\le\log(e(1+y))\le\log\frac{eL}\omega .
\]
So the left sum is at least \(b\ph(y)-b\log(e^2L/b)\ge b\ph(y)-2L\). If
there are \(m_0\) entries of this kind in total, the logarithm of the number
of choices for them is at least \(m_0\ph(y)-4M/\omega'\).

\emph{Entries with \(i>L\).} Let \(m=M-m_0\) be their number, and put
\(y'=(1-\zeta)y-3(1+y)/\omega'\). When \(\nu\) is small, \(\zeta\le1/4\) and
\(\omega'\ge24\), and then \(y\ge24/\omega'\) gives \(y/2\le y'\le y\). We
count vectors in \(\{0,\ldots,L-1\}^m\) with sum at most
\(y'M+(1+y)M/\omega'\). Together with the entries of the first kind they
give at most \((1-\zeta)yM\) inversions, as required.

Let \(A\) be geometric with \(\Prob(A=j)=(1+y')^{-1}(y'/(1+y'))^j\) for
\(j\ge0\). It has mean \(y'\). Put \(t=\Prob(A\ge L)=(y'/(1+y'))^L\). Since
\(\log(1+1/y')\ge1/(1+y')\) and \(L\ge\omega(1+y')\), we have
\(t\le e^{-\omega}\le1/2\). Let \(A_1,\ldots,A_m\) be independent copies of
\(A\) conditioned on \(A<L\), and let \(\Sigma\) be their sum. Then
\[
 y'-t(L+y')\le\E A_1\le y',\qquad
 \E A_1^2\le2\,\E A^2\le4y'(1+y').
\]
With probability at least \(3/4\), Chebyshev's inequality gives
\(|\Sigma-\E\Sigma|\le\Delta\) with \(\Delta=4\sqrt{My'(1+y')}\). In this
event \(\Sigma\le y'M+4\sqrt M(1+y)\le y'M+(1+y)M/\omega'\), because
\(\omega'\le2\nu^{-1/2}\le2\sqrt{M/r}\le\sqrt M/4\). A vector with sum
\(j\) has probability \((1-t)^{-m}(1+y')^{-m}(y'/(1+y'))^j\). So the event
contains at least
\[
 \tfrac34(1-t)^m(1+y')^m(1+1/y')^{\E\Sigma-\Delta}
\]
vectors. The logarithm of this number is at least
\[
 m\ph(y')-Mt(L+y')\log(1+1/y')-\Delta\log(1+1/y')-2Mt-1 .
\]
Here \(\log(1+1/y')\le(y'(1+y'))^{-1/2}\), so
\(\Delta\log(1+1/y')\le4\sqrt M\). If \(x=L\log(1+1/y')\), then
\(x\ge\omega\ge1\) and \(tL\log(1+1/y')=xe^{-x}\le\omega e^{-\omega}\). Also
\(ty'\log(1+1/y')\le t\le e^{-\omega}\). As \(e^{-\omega}\le\nu\) and
\(M^{-1/2}\le\sqrt\nu\), the total loss is \(O(M\sqrt\nu\log(1/\nu))\).

Finally \(\ph'(y')=\log(1+1/y')\le\log(1+2/y)\), so concavity gives
\[
 \ph(y)-\ph(y')\le\Big(\zeta y+\frac{3(1+y)}{\omega'}\Big)
 \log\Big(1+\frac2y\Big)\le2\zeta+\frac{12\log\omega'}{\omega'} .
\]
For the last step use \(y\log(1+2/y)\le2\) and treat \(y\ge1\) and
\(24/\omega'\le y<1\) separately. Since \(\zeta\), \(1/\omega'\) and
\(\log\omega'/\omega'\) are all \(O(\sqrt\nu\log(1/\nu))\), adding the
two kinds of entries proves \eqref{eq:family}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp} and Corollary~\ref{cor:sqrt}]
For \(r\ge2\), taking \(\nu\log r\) sufficiently small in terms of the lower
bound for \(H\) ensures \(r\ge64\) and \(\nu\le\nu_0\). The upper bound is
\eqref{eq:upper}. The lower bound is \eqref{eq:family}, because
\(\mathcal S_{M,r}(H)\) is a subset of the set counted by \(N_{M,r}(H)\).
Since \(r\to\infty\) and \(\nu\log r\to0\), we have \(\nu\to0\).
After division by \(M\), both error bounds tend to zero, as
\(\sqrt\nu\log(1/\nu)\to0\) and \(\sqrt{\nu\log r}\to0\).

For the corollary, \(\nu\) is of order \(\log M/\sqrt M\), which gives the
stated error. Replacing \(r\) by \(\beta\sqrt M\) changes the argument of
\(\ph\) by a factor \(1+O(M^{-1/2})\), and \eqref{eq:phi} applies. As
\(y\to\infty\), \(\ph(y)=\log y+1+O(1/y)\). This gives \eqref{eq:main}, and
subtracting \(\log M!=M\log M-M+O(\log M)\) gives \eqref{eq:tail}.
\end{proof}

\subsection{Averaging over blocks}\label{sec:averaging}

\begin{lemma}[Block average]\label{lem:average}
Let \(\mathcal B\) be the group of all permutations preserving a given
partition of \([M]\) into blocks, and let \(g\) be uniform on
\(\mathcal B\). If \(T\) is a uniform \(r\)-subset of \([M]\), then
\[
 \E_gF_r(g)=\Prob(T\text{ has at most one point in each block}).
\]
\end{lemma}
\begin{proof}
If \(T\) has two points in one block, exchanging their values is a
bijection of \(\mathcal B\) that reverses \(\epsilon_g(T)\), so the average
of \(\epsilon_g(T)\) is zero. Otherwise \(\epsilon_g(T)=1\), because there
are no inversions between blocks.
\end{proof}

If the probability in the lemma is at least \(2e^{-H}\), then
\(F_r\le1\) shows that at least a fraction \(e^{-H}\) of the group has
\(F_r(g)\ge e^{-H}\), and so
\begin{equation}\label{eq:avgcount}
 \log N_{M,r}(H)\ge\log|\mathcal B|-H .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:count}]
\emph{Lower bound.} Put \(X=HM/r^2\) and \(d=\max\{1,\lfloor X/2\rfloor\}\).
Use blocks of length \(d\) and a possible last block of length \(b<d\).
After \(j\) points of \(T\) have been drawn in distinct blocks, the next
one falls into an occupied block with probability at most
\(j(d-1)/(M-j)\). Here \(rd/M\le r/M+H/(2r)\) tends to zero uniformly, so
the probability \(P\) in Lemma~\ref{lem:average} satisfies
\[
 -\log P\le(1+o(1))\frac{(d-1)r^2}{2M}\le(1+o(1))\frac H4 .
\]
For large \(r\) and \(H\ge1\) this gives \(P\ge2e^{-H}\). Use
\(\log j!\ge j\log j-j\) for \(j\ge1\) and \(b\log(d/b)\le d/e\) for
\(b>0\), with zero loss for \(b=0\). Thus
\[
 \log|\mathcal B|=\lfloor M/d\rfloor\log d!+\log b!
 \ge M\log d-M-d/e\ge M\log X-O(M),
\]
because \(d\ge X/4\). Also \(H=O(M)\), and \eqref{eq:avgcount} gives the
lower bound.

\emph{Upper bound.} Let \(|F_r(g)|\ge e^{-H}\), and let \(r\) be so large
that \(16\le r\le M/16\). By Theorem~\ref{th:variation},
\[
 V_D(g)\le S_H,\qquad
 S_H=50(M/r)^2\big(H+\log(2/p_{M,r})\big)=O(HM^2/r^2).
\]
Record \(g(1)\), and for each jump \(g(i+1)-g(i)\) record its sign, its
size modulo \(D\) and whether its size is at least \(D\). For the jumps of
size at least \(D\) record also the quotient by \(D\), which has at most
\(2r\) possible values. These data determine \(g\). The residues modulo
\(D\) have sum at most \(V_D(g)\), and at most \(S_H/D\) jumps need the
quotient. So
\[
 \log N_{M,r}(H)\le \log M+2M\log 2+
 M\log\!\big(e(1+S_H/M)\big)+(S_H/D)\log(2r).
\]
The third term is \(M\log(HM/r^2)+O(M)\), because
\(HM/r^2\ge C_0^{-2}\). The last term is \(O((HM/r)\log r)\), which is
\(O(M)\) by the upper limit on \(H\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cutoff}]
The hypotheses give \(H\to\infty\). Fix \(t\in(0,1)\) and put
\(n=\lfloor tHM/r\rfloor\), so that \(n\to\infty\) and \(n=o(M)\). Put
\(\vartheta=\max\{(n+r)/M,1/H\}^{1/2}\), which tends to zero, and
\(H'=(1-t)(1-\vartheta)H\). Let \(g\) act on \([n]\) by an arbitrary
\(b\in S_n\) and on the other \(M-n\) letters by some
\(g'\in\mathcal S_{M-n,r}(H')\), which exists by
Proposition~\ref{prop:family}. Average over \(b\). As in
Lemma~\ref{lem:average}, samples with at least two points in \([n]\)
contribute zero. Samples with exactly one point there contribute a positive
multiple of \(F_{r-1}(g')\), which is positive by Lemma~\ref{lem:block}.
Therefore
\[
 \E_bF_r(g)\ge\Prob(T\cap[n]=\varnothing)\,F_r(g')
 \ge\exp\Big\{-\Big(1+O\Big(\frac{n+r}M\Big)\Big)\frac{rn}M-H'\Big\}
 \ge2e^{-H}.
\]
The last step holds for large \(r\), because \(rn/M\le tH\) and both
\((n+r)/M\) and \(1/H\) are \(o(\vartheta)\). So for each \(g'\) at least
\(e^{-H}n!\) of the permutations \(b\) give \(F_r(g)\ge e^{-H}\).

Let \(y=HM/(2r^2)\). Since \(H\log r/r\) is bounded below and
\(r\log r=o(M)\), we have \(y\to\infty\). Apply \eqref{eq:family} with
\(M-n\) and \(H'\) in place of \(M\) and \(H\). Since
\(\ph(y)=\log y+1+o(1)\) and \(H\) and \(n\) are \(o(M)\),
\begin{align*}
 \log N_{M,r}(H)
 &\ge\log n!-H+(M-n)\ph\!\left(\frac{H'(M-n)}{2r^2}\right)-o(M)\\
 &=M\ph(y)+n\log(n/y)+M\log(1-t)-o(M).
\end{align*}
As \(n/y=(2+o(1))tr\), we have
\(n\log(n/y)=(t+o(1))M\,\frac{H\log r}r\). For \(\kappa=\infty\) the claim
follows at once. For finite \(\kappa\) the lower limit is at least
\(t\kappa+\log(1-t)\), and \(t=1-1/\kappa\) gives
\(\kappa-1-\log\kappa\).
\end{proof}

\section{Three applications}\label{sec:applications}
For an order \(\pi\in S_M\) of the labels consider the vector of signs
\(\epsilon_\pi(T)\), indexed by the \(r\)-subsets \(T\) of \([M]\). With
\(T\) uniform, define the (uncentered) correlation
\begin{equation}\label{eq:signcorr}
 \corr_r(\pi,\sigma)=\E_T\,\epsilon_\pi(T)\epsilon_\sigma(T)
     = F_r(\sigma\pi^{-1}).
\end{equation}
The second equality holds because
\(\epsilon_\pi(T)\epsilon_\sigma(T)=\epsilon_{\sigma\pi^{-1}}(\pi(T))\),
comparing one pair of labels at a time, and \(\pi(T)\) is uniform. For
every \(\pi\), exactly \(N_{M,r}(H)\) orders \(\sigma\) satisfy
\(|\corr_r(\pi,\sigma)|\ge e^{-H}\).

In Sections~\ref{sec:extract} and~\ref{sec:packing} let \(r\) and \(H\)
satisfy the hypotheses of Theorem~\ref{th:sharp}, and let \(H\to\infty\).
We use the notation
\[
 \gamma=\log\frac\alpha{\beta^2}\qquad\text{when }
 r=\lfloor\beta\sqrt M\rfloor\text{ and }H=\alpha\log M
\]
for the square-root scale. Since \(\ph'(u)\le1/u\), we have
\(\ph(2y)-\ph(y)\le\int_y^{2y}du/u=\log2\).

\subsection{The sign on one public subset}\label{sec:extract}
Let \(X\) be a random order with an arbitrary distribution on \(S_M\), and
let \(T\) be uniform and independent of \(X\). The min-entropy of \(X\) in
natural units is \(H_\infty(X)=-\log\max_\pi\Prob(X=\pi)\). For an
independent fair sign \(\chi\) define
\[
 \Delta(X)=d_{\tv}\bigl((T,\epsilon_X(T)),(T,\chi)\bigr),
 \qquad d_{\tv}(P,P')=\tfrac12\sum_z|P(z)-P'(z)|.
\]
This is the criterion for a strong extractor with one output bit
\cite[Definition 6.16 and Proposition 6.25]{Vadhan}. The seed is the subset
itself, and the error averages over the revealed seed. If \(X\) is fixed at
\(3214\) and \(r=2\), for example, three pairs give each sign. The sign
alone is fair, yet the pair determines it and \(\Delta(X)=1/2\).

\begin{theorem}[Min-entropy for a fair sign]\label{th:extract}
For every \(1\le r\le M\), \(H'\ge0\) and every \(X\) with
\(H_\infty(X)\ge K\),
\begin{equation}\label{eq:extract}
 \Delta(X)=\tfrac12\E_T\bigl|\E_X \epsilon_X(T)\bigr|
 \ \le\ \tfrac12\sqrt{e^{-H'}+N_{M,r}(H')e^{-K}} .
\end{equation}
Let \(r\) and \(H\) be as above and fix \(\eps>0\). For all sufficiently
large \(r\),
\begin{enumerate}
 \item every \(X\) with \(H_\infty(X)\ge M\ph(HM/r^2)+\eps M\) has
       \(\Delta(X)\le e^{-H}\),
 \item some \(X\) with \(H_\infty(X)\ge M\ph(HM/(2r^2))-\eps M\) has
       \(\Delta(X)>e^{-H}\).
\end{enumerate}
At the square-root scale, \(M\log\log M+(\gamma+1+\eps)M\) suffices and
\(M\log\log M+(\gamma+1-\log2-\eps)M\) does not.
\end{theorem}
\begin{proof}
At fixed \(T\) the two sign probabilities are \((1\pm m(T))/2\), where
\(m(T)=\E_X\epsilon_X(T)\). This gives the equality in \eqref{eq:extract}.
For an independent copy \(X'\) of \(X\), Cauchy--Schwarz and
\eqref{eq:signcorr} give
\[
 4\Delta(X)^2\le \E_T m(T)^2=\E\,\corr_r(X,X').
\]
Given \(X=\pi\), the orders with absolute correlation at least \(e^{-H'}\)
have total \(X'\)-mass at most \(N_{M,r}(H')e^{-K}\), and their correlations
are at most one. Elsewhere \(e^{-H'}\) is an upper bound.

For (1) take \(H'=2H\). By Theorem~\ref{th:sharp} the second term under the
root is at most \(e^{-\eps M/2}\) for large \(r\), and this is at most
\(e^{-2H}\) because \(H=o(M)\). So \(\Delta(X)\le e^{-H}/\sqrt2\). For (2)
let \(X\) be uniform on \(\mathcal S_{M,r}(H-\log3)\). Every member has
\(F_r\ge3e^{-H}\), so
\(\Delta(X)\ge\frac12\E_XF_r(X)\ge\frac32e^{-H}\). Since \(H\to\infty\),
\eqref{eq:family} and \eqref{eq:phi} give the min-entropy.
\end{proof}

The theorem concerns a single output sign. It gives no guarantee for
several signs computed from the same order.

\subsection{Orders with uncorrelated signs}\label{sec:packing}
Let \(P_{M,r}(H)\) be the largest size of a family
\(\mathcal C\subseteq S_M\) with \(|\corr_r(\pi,\sigma)|<e^{-H}\) for all
distinct \(\pi,\sigma\in\mathcal C\). The relative Hamming distance between
two sign vectors is \((1-\corr_r(\pi,\sigma))/2\), so the condition excludes
both near agreement and near opposition.

\begin{theorem}[Packing of sign vectors]\label{th:packing}
For \(r\) and \(H\) as above,
\[
 \log M!-M\ph\!\left(\frac{HM}{2r^2}\right)-o(M)
 \le\log P_{M,r}(H)\le
 \log M!-M\ph\!\left(\frac{HM}{4r^2}\right)+o(M).
\]
At the square-root scale, \(\log P_{M,r}(H)\) lies between
\(M\log M-M\log\log M-(\gamma+2-\log2)M-o(M)\) and
\(M\log M-M\log\log M-(\gamma+2-2\log2)M+o(M)\).
\end{theorem}
\begin{proof}
The lower bound is the Gilbert argument \cite[\S1]{Guruswami}. Each member
of a largest family excludes at most \(N_{M,r}(H)\) orders, including
itself, and any order that is not excluded could be added. So
\(P_{M,r}(H)\ge M!/N_{M,r}(H)\).

For the upper bound let \(\mathcal S=\mathcal S_{M,r}(H/2)\). Suppose that
\(g\pi=g'\sigma\) for some \(g,g'\in\mathcal S\) and distinct
\(\pi,\sigma\in\mathcal C\). Then \(\sigma\pi^{-1}=g'^{-1}g\), and
Proposition~\ref{prop:family} gives
\(\corr_r(\pi,\sigma)=F_r(g'^{-1}g)\ge e^{-H}\), a contradiction. So the
sets \(\mathcal S\pi\) with \(\pi\in\mathcal C\) are disjoint, and
\(|\mathcal C|\,|\mathcal S|\le M!\). Now use \eqref{eq:family}.
\end{proof}

The two bounds correspond to balls of radius \(HM^2/(2r^2)\) and half this
radius in the Kendall distance \(\inv(\sigma\pi^{-1})\). To this
accuracy they are the Gilbert and sphere-packing bounds for codes in that
metric, which are compared in \cite{BM}. Separation of the pairs gives neither
joint independence of the sign vectors nor an efficient decoder.

\subsection{Detecting an unknown order}\label{sec:detection}
Suppose that an order of many labels is visible only through noisy signs
on random subsets. For \(r=2\) these are noisy comparisons, and detecting
or recovering a planted ranking from them is a well-studied problem, see
Kunisky, Spielman and Yu \cite{KSY}. Yu \cite{Yu} studies random
constraints on the order of more labels, and Mossel, Sly and Sohn
\cite{MSS} treat planted factor graphs. We take \(r\asymp\sqrt M\) and
ask how many signs show that an order from a given family is present at all.

Let \(0<\theta<1\), and let \(\Pi\subseteq S_M\) be a known non-empty
family. Write \(A=\log|\Pi|\). Under both \(P_0\) and \(P_\pi\), \(\pi\in\Pi\),
we observe independent pairs \((T_i,Y_i)\), \(i\le m\), with \(T_i\) a uniform
\(r\)-subset. Given \(T_i\), the sign \(Y_i\) is fair under \(P_0\) and equals
\(\epsilon_\pi(T_i)\) with probability \((1+\theta)/2\) under \(P_\pi\).
The relative entropy of one observation is
\[
 I=\frac{1+\theta}2\log(1+\theta)+\frac{1-\theta}2\log(1-\theta).
\]

\begin{theorem}[Detection threshold]\label{th:detect}
Fix \(C\ge1\), \(\theta,\delta\in(0,1)\) and \(\eps>0\). Let
\(r\to\infty\) with \(C^{-1}\sqrt M\le r\le C\sqrt M\). Uniformly over
families \(\Pi\) with
\begin{equation}\label{eq:size}
 A\ge M\log\log M+\Big(1-\log2+\log\frac M{r^2}+\eps\Big)M,
\end{equation}
the following holds.
\begin{enumerate}
 \item If \(m\le(1-\delta)A/I\), the mixture
 \(|\Pi|^{-1}\sum_{\pi\in\Pi}P_\pi\) is at total variation distance
 \(o(1)\) from \(P_0\).
 \item If \(m\ge(1+\delta)A/I\), there is a test whose error probabilities
 under \(P_0\) and under every \(P_\pi\), \(\pi\in\Pi\), are \(o(1)\).
\end{enumerate}
\end{theorem}
\begin{proof}
Let \(L_\pi=\prod_{i\le m}(1+\theta Y_i\epsilon_\pi(T_i))\) be the density
of \(P_\pi\) relative to \(P_0\). Under \(P_\pi\), \(\log L_\pi\) is a sum of
\(m\) independent copies of a bounded variable with mean \(I\). Its law
does not depend on \(\pi\).

\emph{Part (2).} Accept the presence of an order if
\(\log L_\sigma>\frac{1+\delta/2}{1+\delta}\,mI\) for some
\(\sigma\in\Pi\). This threshold is at least \((1+\delta/2)A\). Since
\(\E_0L_\sigma=1\), Markov's inequality and a union bound give a false
acceptance with probability at most \(e^{-\delta A/2}\). Under \(P_\pi\),
\(\log L_\pi\) exceeds the threshold with probability \(1-O(1/m)\) by
Chebyshev's inequality.

\emph{Part (1).} For \(\pi,\sigma\in\Pi\), \eqref{eq:signcorr} gives
\begin{equation}\label{eq:pair}
 \E_0L_\pi L_\sigma=\big(1+\theta^2F_r(\sigma\pi^{-1})\big)^m .
\end{equation}
Put \(\widetilde L_\pi=L_\pi\1_{\{\log L_\pi\le(1-\delta/2)A\}}\) and
\(\overline L=|\Pi|^{-1}\sum_\pi\widetilde L_\pi\). Under \(P_\pi\) the mean
of \(\log L_\pi\) is at most \((1-\delta)A\) and its variance is \(O(A)\),
so \(\E_0\overline L=1-o(1)\). To bound \(\E_0\overline L^2\), split the
pairs according to \(f=|F_r(\sigma\pi^{-1})|\). Put \(l=\log M\). Then
\(m=O(Ml)\).
\begin{itemize}
\item If \(f<1/(Ml^2)\), then
\(\E_0\widetilde L_\pi\widetilde L_\sigma\le e^{\theta^2mf}=1+o(1)\).
\item If \(1/(Ml^2)\le f<1/l^2\), then
\(\E_0\widetilde L_\pi\widetilde L_\sigma\le e^{O(M/l)}\). For each
\(\pi\) there are at most \(N_{M,r}(l+2\log l)\) such \(\sigma\), and by
Theorem~\ref{th:sharp}
\[
 \log N_{M,r}(l+2\log l)
 =M\log\log M+\Big(1+\log\frac M{2r^2}\Big)M+o(M)\le A-\eps M+o(M).
\]
So these pairs contribute at most \(e^{-\eps M+o(M)}\).
\item If \(f\ge1/l^2\), there are at most \(N_{M,r}(2\log l)=e^{o(A)}\)
choices of \(\sigma\) for each \(\pi\). Bounding one factor by
\(e^{(1-\delta/2)A}\) and the mean of the other by one, we get a
contribution of at most \(e^{-\delta A/2+o(A)}\).
\end{itemize}
Hence \(\E_0\overline L^2\le1+o(1)\) and \(\E_0|\overline L-1|=o(1)\). The
truncation removed \(o(1)\) of the mass of the mixture, which is therefore at
total variation distance \(o(1)\) from \(P_0\).
\end{proof}

For a random codebook the usual threshold is \(A/I\), as in soft covering
\cite{Cuff}. Dependence between sign vectors here makes a condition such
as \eqref{eq:size} necessary.

\begin{prop}[A smaller family]\label{prop:counter}
Fix \(C\ge1\) and \(\theta\in(0,1)\), and let \(r\to\infty\) with
\(C^{-1}\sqrt M\le r\le C\sqrt M\). Partition \([M]\) into consecutive
blocks of size
\(d=\lfloor\frac{2M}{r^2}(\log M-2\log\log M)\rfloor\), the last possibly
shorter. Let \(\Pi=\{\pi\in S_M:\pi(B)=B\text{ for every block }B\}\). Then
\[
 A=M\log\log M+\Big(\log2-1+\log\frac M{r^2}\Big)M+o(M),
\]
and with \(m=M=o(A/I)\) observations one test has both errors \(o(1)\)
uniformly over \(\Pi\).
\end{prop}
\begin{proof}
Stirling's formula gives \(A=M\log d-M+o(M)\). Keep observation \(i\)
if \(T_i\) meets each block at most once, so \(\epsilon_\pi(T_i)=+1\)
for all \(\pi\in\Pi\). The retention probability \(q\) satisfies
\[
 q\ge\prod_{j=0}^{r-1}\Big(1-\frac{jd}M\Big)
 =\exp\Big\{-\frac{r(r-1)d}{2M}+O\Big(\frac{r^3d^2}{M^2}\Big)\Big\}
 \ge(1-o(1))\frac{(\log M)^2}M .
\]
Put \(a=\theta/2\) and \(Z_i=1+aY_i\) for retained observations, \(Z_i=1\)
otherwise. Then \(\E_0 Z_i=1\) and \(\E_\pi Z_i^{-1}\le1-qa^2\).
Reject the null if \(Z=\prod_i Z_i>e^{Mqa^2/2}\). Independence and
Markov's inequality for \(Z\) and \(1/Z\) bound both errors by
\(e^{-Mqa^2/2}=o(1)\).
\end{proof}

The threshold in \eqref{eq:size} exceeds the log size in
Proposition~\ref{prop:counter} by \((2-2\log2+\eps+o(1))M\).
Both results concern the number of observations and say nothing about computing time.

\section{Examples and exact values}\label{sec:examples}

\subsection{The variance scale}
We record an evaluation of the usual overlap formula for pattern
statistics \cite{EZ}. For \(r=3\) it agrees with
\cite[Eq.~(38)]{JNZ} after normalization.

\begin{prop}\label{prop:variance}
If \(G\) is uniform on \(S_M\) and \(2\le r\le M\), put
\(c_r=r+\1_{\{r\text{ even}\}}\). Then
\[
 \E F_r(G)=0,\qquad
 \E F_r(G)^2=\frac{1+r(M-r)/c_r^2}{\binom Mr}.
\]
\end{prop}
\begin{proof}
Draw \(M\) independent uniform points in the unit square. Reading
the ranks of the second coordinates in order of the first gives
\(G\). On a set of point labels, its pattern sign is the product
of the two coordinate sorting signs. Averaging over point subsets
therefore gives \(F_r(G)\). Each summand has mean zero by swapping
two second coordinates. For two \(r\)-sets differing in at least
two points on each side, the same swap on two unshared points
of the same set annuls the cross moment.

For a pair sharing \(r-1\) points, condition on those points.
The two remaining points are independent. In either coordinate the
conditional mean sorting sign, with the extra point listed last,
is up to sign the alternating sum of the \(r\) uniform spacings.
Their joint law is uniform on the simplex. The diagonal second
moments are \(2/[r(r+1)]\), and the off-diagonal moments are
\(1/[r(r+1)]\), by integrating the constant density \((r-1)!\).
The alternating sum thus has second moment
\[
 \frac{r+\big(\sum_{j=1}^r(-1)^j\big)^2}{r(r+1)}=\frac1{c_r}.
\]
Independence of the two coordinates gives cross moment \(1/c_r^2\).
Each set has \(r(M-r)\) such neighbors and self-product one.
\end{proof}

At \(r\asymp\sqrt M\), using this second moment in Markov's
inequality at level \(M^{-\alpha}\) gives a log upper bound of
order \(-\sqrt M\log M\). The leading term in \eqref{eq:tail}
is \(-M\log M\). That difference matters in
Section~\ref{sec:applications}, where the number of candidates can be as
large as \(M!\).

\subsection{What small jumps and abundant patterns permit}
\paragraph{The extreme case.}
For comparison with \cite{Lehtonen}, suppose \(2\le r\le M-2\)
and \(|F_r|=1\). Replace one of two adjacent positions in the
sample by the other, keeping the remaining \(r-1\) positions.
The sign ratio is \((-1)^j\), where \(j\) counts the retained
values strictly between the two ranks. If among the other \(M-2\)
values there is one inside and one outside this interval, we can
compare two retained sets differing just in that choice.
There is room for the other \(r-2\) positions since \(r\le M-2\).
This would change the parity of \(j\). Thus each adjacent pair of
ranks must be consecutive on the circle, so the order is a rotation
or its reverse. A wrap from one end to the other gives \(j=r-1\),
which excludes such a wrap for even \(r\). Conversely, monotone
orders always have constant sign. Moving a final segment of the identity to
the front changes the inversion count of a list with \(j\) labels from it
by \(j(r-j)\), which is even for odd \(r\). Thus \(|F_r|=1\) holds for
exactly two monotone orders when \(r\) is even and for the \(2M\)
rotations of monotone orders when \(r\) is odd.

The next examples fix \(r\asymp\sqrt M\).

\paragraph{Capping the jumps is necessary.}
Swap the first \(n=\lfloor c\sqrt M\rfloor\) positions of the identity
with \(n\) positions in the upper half separated by at least three.
If the sample avoids the changed positions its sign is positive.
Thus \(F_r\ge1-4rn/M\), bounded away from zero for small fixed \(c>0\).
The isolated upper-half swaps make the uncapped sum
\(\Theta(M^{3/2})\). Using it in place of \(V_D\) in
\eqref{eq:variation} would give a false conclusion.

\paragraph{The exponent in \eqref{eq:variation} has the right order.}
Let even \(d\) divide \(M\), with \(16\le r\) and \(rd\le M/16\). In each
consecutive block of length \(d\) interleave the two halves as
\(1,\frac d2+1,2,\frac d2+2,\ldots,\frac d2,d\). No jump is truncated, and
\(V_D(g)=M(\frac d2-1+\frac2d)-1\ge dM/4\). So \eqref{eq:block} and
\eqref{eq:variation} give
\[
 e^{-2r^2d/M}\le F_r(g)\le\frac{2}{p_{M,r}}e^{-r^2d/(200M)} .
\]
In fact \(\inv(g)=M(d-2)/8\), so \eqref{eq:expansion} gives
\(-\log F_r(g)\sim r^2d/(4M)\) as \(r,d\to\infty\) with \(rd/M\to0\).

\paragraph{No fixed pattern has to be rare.}
Move the \(n\) largest values to the front in any order, leaving
the remainder increasing. Then \(F_r\ge1-2rn/M\). For fixed
\(k\ge3\) use a separate part of this prefix for each of the \(k!\)
patterns, replacing each entry by an increasing run of
\(\lfloor n/(k\,k!)\rfloor\) consecutive values. Every \(k\)-pattern
occurs at least \(\Omega_k(n^k)\) times. For \(k=2\), inversions
across the cut and increasing pairs in the suffix suffice. Let
\(n=\lfloor c\sqrt M\rfloor\) with a small fixed \(c>0\), so that \(F_r\) stays
away from zero. For \(k\ge3\) and large \(M\) these counts exceed
\(M(\log M)^{k-1}\) for every pattern of length \(k\). At this last threshold the few-copy theorem
\cite[Theorem 2.3]{FG} has a logarithmic count of the same form as
\eqref{eq:main}, but its hypothesis need not hold.

\paragraph{Short jumps alone are insufficient.}
Exchange the two halves of an even alphabet. For \(M\ge4\) the order and
its inverse each have exactly one jump larger than one, at the cut.
For \(M=2\) the only jump has length one. For odd \(r\)
the bias is one. For even \(r\) the sign is \((-1)^j\) if \(j\)
positions come from the first half, so
\begin{equation}\label{eq:rotate}
 F_r=\frac{[z^r](1-z^2)^{M/2}}{\binom Mr}
     =(-1)^{r/2}\frac{\binom{M/2}{r/2}}{\binom Mr}.
\end{equation}
Its magnitude is at most \(1/\binom{M/2}{r/2}\), by counting balanced
selections. At \(M=1{,}024\) and \(r=32\) it is
\(1.69\times10^{-31}\). A rotation by just one place has
\(F_r=1-2r/M\) for even \(r\).

\subsection{Exact values}\label{sec:values}
Table~\ref{tab:blocks} compares the exact mean sign with the heuristic
\eqref{eq:heuristic} and with the two upper bounds for permutations that
preserve short blocks. For Theorem~\ref{th:isolated} the rows and
columns consist of one or two consecutive blocks, whichever gives the
smaller value of \eqref{eq:isoblocks}. In every case this bound is
informative, while \eqref{eq:variation} exceeds one.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrr cccc@{}}
\toprule
Permutation & \(M\) & \(r\) & exact \(|F_r|\) & \eqref{eq:heuristic} &
Theorem~\ref{th:isolated} & Theorem~\ref{th:variation}\\
\midrule
Adjacent pairs exchanged & 1,024 & 32 & 0.3560 & 0.3679 & 0.3803 & 3.135\\
 & 4,096 & 64 & 0.3620 & 0.3679 & 0.3739 & 3.152\\
 & 16,384 & 128 & 0.3650 & 0.3679 & 0.3708 & 3.160\\[2pt]
Blocks of four reversed & 1,024 & 32 & 0.0317 & 0.0498 & 0.0589 & 3.104\\
 & 4,096 & 64 & 0.0410 & 0.0498 & 0.0531 & 3.120\\
 & 16,384 & 128 & 0.0455 & 0.0498 & 0.0512 & 3.128\\[2pt]
Blocks of eight interleaved & 1,024 & 32 & 0.2304 & 0.2231 & 0.2715 & 3.057\\
 & 4,096 & 64 & 0.2267 & 0.2231 & 0.2458 & 3.074\\
 & 16,384 & 128 & 0.2249 & 0.2231 & 0.2340 & 3.082\\[2pt]
Blocks of eight shuffled & 1,024 & 32 & 0.0239 & 0.0306 & 0.0814 & 3.032\\
 & 4,096 & 64 & 0.0292 & 0.0326 & 0.0528 & 3.050\\
 & 16,384 & 128 & 0.0287 & 0.0304 & 0.0383 & 3.058\\
\bottomrule
\end{tabular}
\caption{Exact mean signs, the heuristic value and two rigorous upper
bounds. The shuffled blocks are one random choice for each size.}
\label{tab:blocks}
\end{table}

The heuristic is not limited to short blocks. In Table~\ref{tab:mallows}
the inversion digits are independent geometric variables of the stated
mean before truncation to their ranges. This gives the Mallows distribution
\cite{Mallows}. Cut after every \(i\) with \(g([i])=[i]\). The longest blocks
in the three draws at \(M=1{,}024\) have 25, 158 and 596 letters for means
1, 2 and 4. At \(r=32\), Lemma~\ref{lem:block} allows at most two.
The last row moves one label to the far end. Inversion count alone does
not determine bias. For example, \(2314\) and \(2143\) have two inversions
each, but their \(F_3\) values are \(0\) and \(-1\).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l cc cc@{}}
\toprule
 & \multicolumn{2}{c}{\(M=256,\ r=16\)} & \multicolumn{2}{c@{}}{\(M=1{,}024,\ r=32\)}\\
Permutation & \(-\log|F_r|\) & \(2r^2\inv/M^2\) & \(-\log|F_r|\) & \(2r^2\inv/M^2\)\\
\midrule
Inversion table with mean 1 & 2.028 & 2.078 & 2.080 & 2.109\\
Inversion table with mean 2 & 4.130 & 4.188 & 4.152 & 4.158\\
Inversion table with mean 4 & 8.382 & 7.766 & 8.543 & 8.174\\
One label moved to the far end & 0.134 & 1.992 & 0.065 & 1.998\\
\bottomrule
\end{tabular}
\caption{Exact exponents and the heuristic exponent. The first three rows
show one random permutation for each mean and size.}
\label{tab:mallows}
\end{table}

The values in Table~\ref{tab:mallows} come from a standard expansion of a
Pfaffian. Put \(A_{ij}=\operatorname{sgn}(j-i)\) and
\(B_{ij}=\operatorname{sgn}(g(j)-g(i))\). If \(|T|\) is even, the submatrices
\(A_T\) and \(B_T\) have Pfaffians \(1\) and \(\epsilon_g(T)\). Expand the
Pfaffian of the matrix with block rows \((zA,I)\) and \((-I,-B)\) over perfect
matchings. Every matching belongs to one set \(T\) of even size, and the sum is
\(\pm\sum_Tz^{|T|/2}\epsilon_g(T)\). The square of a Pfaffian is the
determinant, so
\[
 \Big(\sum_{|T|\ \text{even}}z^{|T|/2}\epsilon_g(T)\Big)^2=\det(I-zAB).
\]
For even \(r\) the coefficient of \(z^{r/2}\) in the sum on the left is
\(\binom MrF_r(g)\).

Tables~\ref{tab:blocks} and~\ref{tab:mallows}
illustrate the exponent in \eqref{eq:heuristic} for single
permutations. They are not evidence for the asymptotic count, whose error
terms are still large at these sizes.

\section{Independent selection}\label{sec:bernoulli}
Let \(T\) now contain each position independently with probability \(\rho\),
and put \(\Phi_\rho(g)=\E\epsilon_g(T)\). This mean sign satisfies a bound of
the same form as Theorem~\ref{th:variation}, with a shorter proof. We include
it for comparison. The examples after the proof show that it
cannot replace the argument for a fixed sample size.

\begin{prop}[Independent selection]\label{prop:bern}
For \(0<\rho\le1/2\) and every \(g\in S_M\),
\begin{equation}\label{eq:bern}
 |\Phi_\rho(g)|\le\exp\!\left\{-\frac{\rho^2}{80}
 \sum_{i=1}^{M-1}\min\{\rho^{-1},s_i\}\right\},\qquad
 s_i=|g(i+1)-g(i)|-1 .
\end{equation}
\end{prop}
\begin{proof}
\emph{Reduction to a kernel.} Let \(A\) be the adjacency matrix over
\(\mathbb F_2\) of the graph whose edges are the inversions of \(g\), and let
\(Q(x)=\sum_{i<j}A_{ij}x_ix_j\). Let \(Y\) contain each position
independently with probability \(2\rho\), and keep each element of \(Y\) with
probability \(1/2\). The resulting set has the law of \(T\). For a set \(Z\)
of positions let \(O(Z)\) be the set of positions that form an inversion
with an odd number of elements of \(Z\). Fix \(Y\) and let \(x,z\) be
independent uniform binary vectors supported on \(Y\). As in \cite{CS},
\begin{align*}
 \Big(\E_x(-1)^{Q(x)}\Big)^2
 &=\E_{x,z}(-1)^{Q(x)+Q(x+z)}
  =\E_z(-1)^{Q(z)}\,\E_x(-1)^{x^{\top}Az}\\
 &\le2^{-|Y|}\,\#\{Z\subseteq Y:Y\cap O(Z)=\varnothing\}.
\end{align*}
Average over \(Y\), use Cauchy--Schwarz, and sum over \(Y\supseteq Z\)
first. The sum over \(Y\) vanishes if \(Z\) meets \(O(Z)\). With
\(0^0=1\) in the case \(\rho=1/2\), this gives
\begin{align*}
 \Phi_\rho(g)^2
 &\le\sum_Z\ \sum_{\substack{Y\supseteq Z\\ Y\cap O(Z)=\varnothing}}
   \rho^{|Y|}(1-2\rho)^{M-|Y|}\\
 &\le\sum_Z\rho^{|Z|}(1-\rho)^{M-|Z|}
   \left(\frac{1-2\rho}{1-\rho}\right)^{|O(Z)|}
 \le\E e^{-\rho|O(Z)|},
\end{align*}
where in the last expression \(Z\) contains each position independently with
probability \(\rho\).

\emph{Neighboring positions.} Let \(\chi_i=1\) if exactly one of \(i\) and
\(i+1\) lies in \(O(Z)\), and \(\chi_i=0\) otherwise. Then
\(\sum_i\chi_i\le2|O(Z)|\). A position other than \(i\) and \(i+1\) forms an
inversion with exactly one of them if and only if its value lies strictly
between \(g(i)\) and \(g(i+1)\). So \(\chi_i\) is the parity of
\(|Z\cap N_i|\), where \(N_i\) consists of the positions with such values,
together with \(i\) and \(i+1\) if these two form an inversion.

\emph{Fresh values.} Put \(D=\lfloor1/\rho\rfloor\) and
\(\ell_i=\min\{D,s_i\}\), and let \(a_i'\) be the larger of \(g(i)\) and
\(g(i+1)\). Divide the indices \(i<M\) into \(2(D+1)\) classes according to
\(a_i'\bmod(D+1)\) and the first or second occurrence of \(a_i'\). Process a
class in increasing order of \(a_i'\). The values of \(g\) on the earlier sets
\(N_j\) in the class are at most \(a_i'-D-1\), so the \(\ell_i\) values just
below \(a_i'\) have not been used. The corresponding positions belong to
\(N_i\). Given the rest of \(Z\), the number of them in \(Z\) has each
parity with probability at least \((1-(1-2\rho)^{\ell_i})/2\), and so
\(\chi_i=1\) with at least this probability.

Put \(t=\rho(D+1)>1\). By H\"older's inequality over the classes,
\[
 \E e^{-\rho|O(Z)|}\le\E e^{-(\rho/2)\sum_i\chi_i}
 \le\prod_{\text{classes}}\Big(\E\prod_{i\ \text{in the class}}
 e^{-t\chi_i}\Big)^{1/(2(D+1))} .
\]
Iterating within a class, the conditional mean of \(e^{-t\chi_i}\) is at most
\[
 1-\frac{(1-e^{-1})(1-e^{-2\rho\ell_i})}2
 \le\exp\Big\{-\frac\rho{10}\min\{\rho^{-1},s_i\}\Big\},
\]
because \(\rho\ell_i\le1\), \(1-e^{-2u}\ge(1-e^{-2})u\) for
\(0\le u\le1\), and \(D\ge2/(3\rho)\). Since \(2(D+1)\le4/\rho\), this gives
\(\Phi_\rho(g)^2\le\exp\{-\frac{\rho^2}{40}\sum_i\min\{\rho^{-1},s_i\}\}\).
\end{proof}

\paragraph{Different sample sizes can cancel.}
The quantity \(\Phi_\rho\) averages the \(F_j\) with binomial weights, where
\(F_0=1\). For the decreasing order
\(F_j=(-1)^{\binom j2}=\operatorname{Re}((1-i)i^j)\) with \(i^2=-1\), so
\[
 |\Phi_\rho|\le\sqrt2\,|1-\rho+i\rho|^M\le\sqrt2\,e^{-M\rho(1-\rho)} .
\]
At \(\rho=r/M\) with \(r\to\infty\) and \(r\le M/2\) this tends to zero, while
\(|F_r|=1\). A bound on \(\Phi_\rho\) alone therefore says nothing about a
single \(F_r\).

\paragraph{Selecting half of the positions.}
The count also changes scale. Fix \(\alpha>0\) and suppose that
\(|\Phi_{1/2}(g)|\ge M^{-\alpha}\). By \eqref{eq:bern} at most
\(320\,\alpha\log M\) indices have \(|g(i+1)-g(i)|\ge2\). Between
these indices \(g\) runs monotonically through consecutive integers, so
each run is determined by its length, its first value and its direction. The
log number of such permutations is \(O((\log M)^2)\). Conversely, exchange
the entries in \(u=\lfloor\alpha\log_2M\rfloor\) of the
\(\lfloor M/2\rfloor\) pairs \(\{2i-1,2i\}\). Then
\(\Phi_{1/2}=2^{-u}\ge M^{-\alpha}\), and there are
\(\binom{\lfloor M/2\rfloor}u\) choices. So the log count is of order
\((\log M)^2\), far below \eqref{eq:main}.

\section{Open questions}\label{sec:open}
\begin{enumerate}
\item \emph{The range of the formula.} Theorem~\ref{th:sharp} needs
\(H\log r/r\to0\). For \(r\log r=o(M)\) and \(H=o(r)\), Theorem~\ref{th:cutoff}
shows that the formula fails when the limit is above one. What is \(\log N_{M,r}(H)\) to within
\(o(M)\) for limits in \((0,1]\), and by how much does it exceed the formula
above one? Is the condition \(r\log r=o(M)\) necessary?
\item \emph{Typical members.} Theorem~\ref{th:sharp} compares the sizes of two
sets. Reversing \(g\) keeps \(|F_r(g)|\), and for odd \(r\) so does rotating
its positions or its values. Can such changes bring a typical permutation
with \(|F_r(g)|\ge e^{-H}\) to \((1+o(1))HM^2/(2r^2)\) inversions?
\item \emph{The factor of two.} At the square-root scale the limiting
gap in Theorems~\ref{th:extract} and~\ref{th:packing} is \(\log2\) per letter
as \(\eps\) tends to zero.
Is either side sharp?
\item \emph{Detection.} Between the sizes in Proposition~\ref{prop:counter}
and in \eqref{eq:size}, which property of the relative orders
\(\sigma\pi^{-1}\) in a family decides whether \(A/I\) is the threshold?
\item \emph{Practical constants.} The error in our upper bound comes
mostly from recording the cells, and the number of cells is controlled by
Theorem~\ref{th:variation}. Is there an inequality with
a sharp constant that handles long jumps and local disorder together?
\end{enumerate}

\section*{Research process and disclosure}
At Runlev, Matthew Maggio set the research objective and directed the work.
Matthew Maggio reviewed the manuscript and takes responsibility for its
contents.
\mbox{OpenAI} Codex (\texttt{gpt-6.3-astra}) and Anthropic
Claude (\texttt{claude-opus-5-5} and \texttt{claude-opus-5-6}) were
used extensively to develop the results, search the literature, run computational
checks, critique the proofs and draft the manuscript. Claude developed the
isolated-pair inequality, the proofs of Theorems~\ref{th:sharp}
and~\ref{th:cutoff} and the applications. Codex developed the Lean proofs,
including the argument for Proposition~\ref{prop:bern} used here. A separate
AI assistant suggested \eqref{eq:extract} and the packing lower bound.
Codex clarified the hypotheses, examples and error normalization, supplied
the explicit eight-letter construction and revised Proposition~\ref{prop:counter}
to use the exact family and test from the formalization.
A separate Codex agent compared the Lean statements with the manuscript.
The manuscript has not undergone external peer review.

\paragraph{Formal verification.}
The project builds with Lean and Mathlib~4.24.0. A transitive audit of every
project declaration found only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}. Some proofs use different arguments. Lean verifies
the Mallows block lengths from the inversion digits. The Python sampler
is outside the formalization. See \href{https://github.com/MattMagg/permutation-signs/blob/main/PROGRESS.md}{\texttt{PROGRESS.md}} for the correspondence
between the paper and Lean.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{.30\linewidth}@{\hspace{.035\linewidth}}p{.665\linewidth}@{}}
\toprule
Manuscript & Scope of the Lean proofs\tabularnewline
\midrule
\raggedright Section~\ref{sec:intro} and Figures~\ref{fig:isolated} and~\ref{fig:windows} &
\raggedright Sampling identities and limits, cell cost comparison, both
illustrations and all four rounded values at \(M=16{,}384\).\tabularnewline[2pt]
\raggedright Theorem~\ref{th:sharp}, Corollary~\ref{cor:sqrt} &
\raggedright Both error terms, the inversion-ball comparison and the full
expansions in \eqref{eq:main} and \eqref{eq:tail}, including rounding.\tabularnewline[2pt]
\raggedright Theorems~\ref{th:cutoff} and~\ref{th:count} &
\raggedright Both cutoff limits, the block estimates and the uniform count.\tabularnewline[2pt]
\raggedright Theorems~\ref{th:variation} and~\ref{th:isolated},
Lemmas~\ref{lem:dup}--\ref{lem:lowertail}, Proposition~\ref{prop:fixed} &
\raggedright Both variation bounds, Poisson counts and fresh intervals,
both isolated-pair formulas, conditioning, the lower tail, the coupling
for fixed samples and the recording and pattern bounds in Section~\ref{sec:upper}.\tabularnewline[2pt]
\raggedright Lemma~\ref{lem:block}, Proposition~\ref{prop:family},
Lemma~\ref{lem:average} &
\raggedright Deletion ratios, \eqref{eq:expansion} with constant 80, the
truncated geometric law, both bias guarantees and the block average.\tabularnewline[2pt]
\raggedright Theorems~\ref{th:extract} and~\ref{th:packing} &
\raggedright Finite inequalities, entropy margins, both scales with linear
terms, and the Kendall distance comparison.\tabularnewline[2pt]
\raggedright Theorem~\ref{th:detect}, Proposition~\ref{prop:counter} &
\raggedright The observation law, both sides of the uniform threshold and,
for the block group, the log size to within \(o(M)\), \(M=o(A/I)\),
the retention expansion and both test errors.\tabularnewline[2pt]
\raggedright Proposition~\ref{prop:variance} and Section~\ref{sec:examples} &
\raggedright Moments by counting and by spacings, extreme bias, capping,
interleaving, patterns, rotations, Pfaffians, determinants and the three
Mallows block lengths.\tabularnewline[2pt]
\raggedright Proposition~\ref{prop:bern} and Section~\ref{sec:bernoulli} &
\raggedright The binary kernel and decay for \(0<\rho\le1/2\),
cancellation, runs and the comparison of the two log counts.\tabularnewline
\bottomrule
\end{tabular}
\caption{Lean proofs of the 19 numbered results, intermediate claims and
examples. Tables~\ref{tab:blocks} and~\ref{tab:mallows} and the open questions are excluded.}
\label{tab:lean}
\end{table}

\paragraph{Reproducibility.}
Two programs accompany the source. Both use only the standard library of
Python 3.10 or later and stop at the first failed check.
For five letters, \texttt{isolated\_check.py} tests \eqref{eq:isolated} for
\(2\le r\le5\) on every order and grid with some \(\tau_c>0\). It also tests
400 random cases on seven to ten letters and exhibits failures without the
line condition. It checks Lemma~\ref{lem:lowertail} in 36 cases,
Lemma~\ref{lem:average} for all interval partitions of seven letters and the
kernel and parity bounds of Proposition~\ref{prop:bern} at \(\rho=1/4,1/7\)
for all orders of six letters. It evaluates the cell cost at nine sizes and
computes Tables~\ref{tab:blocks} and~\ref{tab:mallows} and the block lengths.
\texttt{sign\_check.py} tests the identities of
Section~\ref{sec:jumps}, the steps of Lemma~\ref{lem:block},
Proposition~\ref{prop:variance}, the extreme case, \eqref{eq:signcorr} and
\eqref{eq:extract} on small cases. The proofs do not depend on these checks.

\end{document}